\documentclass[12pt,letterpaper]{amsart}
\usepackage[letterpaper,inner=1in,outer=1.5in,top=1.32in,textheight=7.66in,headheight=12pt,headsep=13pt,footskip=23pt]{geometry}
\usepackage{amssymb,mathtools,microtype,booktabs,enumitem,needspace,placeins}
\usepackage{tikz,graphicx}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{213342}
\definecolor{teal}{HTML}{00675E}
\definecolor{rust}{HTML}{A54121}
\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=red,urlcolor=blue,citecolor=blue]{hyperref}
\usepackage{bookmark}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{simequal}{2245}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorrightbigg}{230B}
\AddToHook{env/thebibliography/begin}{\raggedright}
\setlist{itemsep=.1em,topsep=.3em,leftmargin=1.7em}
\allowdisplaybreaks[1]
\newcommand{\head}[1]{\par\addvspace{.55\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\AddToHook{env/theorem/before}{\Needspace{4\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}
\AddToHook{env/prop/before}{\Needspace{4\baselineskip}}
\AddToHook{env/cor/before}{\Needspace{4\baselineskip}}

\newcommand{\apx}{\FloatBarrier\appendix}
\newcommand{\biblink}[2]{\href{#1}{\emph{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}\newcommand{\HH}{\mathbb H}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\F}{\mathbb F}\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\rt}[1]{\sqrt{\pos{#1}}}

\newcommand{\arcth}{\operatorname{artanh}}

\newcommand{\ii}{\mathrm i}

\newcommand{\Vol}{\operatorname{vol}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Mg}{M_{\rm mag}}
\newcommand{\VM}{V_{\rm mag}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\Ga}{\Gamma}

\makeatletter
\let\baseabstract\@setabstract
\def\@setabstract{\vskip 20pt\baseabstract\vskip -20pt}
\makeatother

\title[Three cusps and the minimal sutured volume]{The Minimal Volume Orientable\\Hyperbolic 3-Manifold with 3 Cusps\\and the Minimal Sutured Volume}
\author{Yue Zhang}
\date{}
\hypersetup{pdfauthor={Yue Zhang},
 pdftitle={The Minimal Volume Orientable Hyperbolic 3-Manifold with 3 Cusps and the Minimal Sutured Volume},
 pdfsubject={Volume minima and rigidity for three cusps and for geodesic boundary},
 pdfkeywords={Hyperbolic Geometry, 3-Manifolds, Hyperbolic Volume, sutured manifolds, cusp packing}}
\AddToHook{cmd/@settitle/before}{\global\topskip=16pt\relax\vspace*{-.66in}}
\AddToHook{cmd/@setauthors/before}{\vspace*{-6pt}}
\AddToHook{cmd/@setabstract/before}{\vspace*{-6pt}}
\begin{document}

\begin{abstract}
We prove that the magic manifold is the unique volume minimizer, up to isometry, among orientable hyperbolic $3$-manifolds with three cusps. To prove this, we establish a volume theorem for orientable hyperbolic $3$-manifolds with nonempty totally geodesic boundary and analyze equality in the reduction of Theorem~1.5 of \href{https://arxiv.org/pdf/2304.09950\#page=3}{[Zha23]}. Our boundary theorem applies when every annular cusp joins distinct boundary components, a condition that holds for sutured manifolds. Up to isometry, exactly two manifolds in this class have volume at most $5.55$. Each is obtained by cutting the magic manifold along an embedded totally geodesic thrice-punctured sphere. Both cuts realize the common minimum of $5.333489\ldots$. We prove the mentioned results without computer assistance.

We also show that if a connected orientable complete hyperbolic $3$-manifold without boundary has at least three cusps and volume at most $5.55$, then it is isometric to the magic manifold.
\end{abstract}

\maketitle
\enlargethispage{1in}
\advance\footskip by 1in
\AddToHookNext{shipout/after}{\global\advance\footskip by -1in}

\section{Introduction}\label{sec:intro}
What is the least volume of an orientable hyperbolic $3$-manifold with three cusps? Conjecture~1.1 of \cite{Zhang} predicts that it is the volume $\VM$ of the magic manifold $\Mg$, the complement of the minimally twisted three-chain link in $S^3$.

\bookmark[level=2,dest=theorem.1.1]{Theorem 1.1. The unique three-cusp minimizer}
\begin{theorem}\label{thm:minimum}
Let $M$ be a connected orientable complete hyperbolic $3$-manifold of finite volume without boundary and with exactly three cusps. Then $\Vol M\ge\VM$, with equality if and only if $M$ is isometric to the magic manifold.
\end{theorem}

We generalize Conjecture~1.4 of \cite{Zhang} from acylindrical taut sutured manifolds to a larger class of manifolds with geodesic boundary. We identify the disk cut and the central cut as the only volume minimizers and establish a volume gap.

\bookmark[level=2,dest=theorem.1.2]{Theorem 1.2. Geodesic boundary}
\begingroup\spaceskip=.29em plus .10em minus .085em\relax
\begin{theorem}\label{thm:boundary}
Let $N$ be a connected, orientable, complete hyperbolic $3$-manifold of finite volume with nonempty totally geodesic boundary. Suppose that the two ends of each annular cusp lie on distinct boundary components. Torus cusps are allowed. Then
\[
   \Vol N\le 5.55 \quad\Longleftrightarrow\quad
   N\cong D\ \text{or}\ N\cong C ,
\]
where $\cong$ denotes isometry. Both cuts have volume $\VM$, and their underlying spaces are not homeomorphic.
\end{theorem}
\endgroup

\begingroup\interlinepenalty=10000
A \emph{pair of pants} means a complete thrice-punctured sphere. A \emph{cut} is the completion of the complement in its intrinsic path metric. Each component of the three-chain link bounds a disk pierced once by each of the other two components. The \emph{disk cut} $D$ uses the geodesic representative of such a twice-punctured disk. The \emph{central cut} $C$ uses the fourth embedded geodesic pair of pants in $\Mg$, the one preserved by the cyclic symmetry of the link.\par
\endgroup

Combining Theorem~\ref{thm:boundary} with Zhang's reduction \cite[Theorem~1.5]{Zhang} gives the lower bound in Theorem~\ref{thm:minimum}. We prove uniqueness by examining equality in the cutting inequality.

We also approach the minimum volume problem through the geometry of cusp packings. This method gives the following stronger result.

\bookmark[level=2,dest=theorem.1.3]{Theorem 1.3. Manifolds with at least three cusps and volume at most 5.55}

\begin{theorem}\label{thm:cusps}
Let $M$ be a connected orientable complete hyperbolic $3$-manifold without boundary. If $M$ has at least three cusps and volume at most $5.55$, then $M$ is isometric to the magic manifold.

In particular, the minimum volume is the same for exactly three cusps and for at least three cusps. It is given by
\begin{equation}\label{eq:magic}
       \VM=\frac{7\sqrt7}{4}L(2,\chi_{-7})=5.333489566898\ldots .
\end{equation}
\end{theorem}

Here $\chi_{-7}$ is the quadratic character modulo seven. Isometries may reverse orientation.

\subsection{From the boundary to three cusps}
Cutting along an embedded totally geodesic pair of pants preserves volume. Each of $D$ and $C$ has two copies of the surface as its boundary, joined by three annular cusps. These annuli pair the punctures of the two boundary components. There is exactly one orientation-reversing isometry respecting the pairing, so the gluing that recovers $\Mg$ is determined by the cut.

Both proofs therefore turn on finding a geodesic pair of pants with one end at each of three different cusps. For Theorem~\ref{thm:minimum} we obtain the surface from equality in the volume estimate of Agol, Storm and Thurston. For Theorem~\ref{thm:cusps} we find it directly from the arrangement of horoballs.

\subsection{Outline of the proofs}
We begin with Theorem~\ref{thm:boundary}. In Sections~\ref{planes} and~\ref{period} we follow the inward normals until two boundary planes are equally near. A bound on the volume swept out by these normals forces the horodisks at the punctures to occupy a large fraction of the boundary. The boundary consists of either two thrice-punctured spheres or two once-punctured tori.

In Sections~\ref{seams} and~\ref{fan} we study the two cases separately. In each case we lift a shortest perpendicular returning to one boundary component and show that exactly three other boundary planes are asymptotic to both endpoint planes. These three contacts determine the length of the perpendicular and a decomposition of the manifold into three congruent truncated tetrahedra. Sections~\ref{tiles} and~\ref{cuts} show that the only two gluings give $D$ and $C$. In Section~\ref{sut} we identify the sutured minimizers and prove Theorem~\ref{thm:minimum}. The key point at equality is that a local metric variation would improve the volume estimate wherever a limiting minimal surface bends.

For Theorem~\ref{thm:cusps} the low cusp volume theorem of Gabai, Haraway, Meyerhoff, Thurston and Yarmola \cite{GHMTY} reduces the problem to three large cusps. In Section~\ref{sec:reduction} we give an embedding criterion in terms of two triangles of cusp lifts. In Sections~\ref{weights} and~\ref{row} we use the cusp weights and the truncated Voronoi estimate of Wang \cite[Sections~3--4 and 14--17]{Wang}. The volume estimate uses all three cusps. If the embedding criterion fails, we obtain three sets of inequalities on the two smaller cusp tori. Each set uses two projections of a single displacement vector. Using this constraint, we rule out all solutions by a finite subdivision in Section~\ref{improve} and Appendix~\ref{proof}. Section~\ref{sec:meridians} completes the proof by regluing and gives a second argument using peripheral translations.

\subsection{The reference volume}\label{sec:value}
We normalize sectional curvature to $-1$. The index-six calculation and covolume formula in \cite[Example~6.8.2 and Theorem~7.4.1]{Thurston} give $\Vol\Mg=\VM$ with $\VM$ as in \eqref{eq:magic}. To check the numerical comparison, write $R_j=(7k+j)^{-2}$ and
\[
 L(2,\chi_{-7})=\sum_{k\ge0}B_k,\qquad B_k=R_1+R_2-R_3+R_4-R_5-R_6 .
\]
For $k\ge1$ the differences $\Delta_j=R_j-R_{j+1}$ are convex in $j$, by integrating a convex function. Hence $R_0-R_7-B_k=\Delta_0+\Delta_6-\Delta_2-\Delta_4\ge0$. The tail telescopes, giving
$\VM<\tfrac74(2.646)(B_0+B_1+1/196)<5.335<5.55$.

\section{Normal flow from the boundary}\label{planes}
We begin the proof of Theorem~\ref{thm:boundary}. Let $N$ satisfy its hypotheses and put $V=\Vol N\le5.55$. In this section we use the volume swept out by inward normals to determine the topology of $\partial N$ up to two possibilities.

\subsection{Walls and strips}
Double along the geodesic boundary. Reflection gives hyperbolic charts, and folding is $1$-Lipschitz, so both halves embed isometrically. The double is complete, since any Cauchy sequence has a subsequence in one half. Its volume is $2V$. In $\HH^3$ take the closure of a component over the interior of $N$, with its stabilizer $\Gamma_N$. Its bounding planes are the \emph{walls}. The mirrors are locally finite by evenly covered charts. A segment leaving our lift crosses a first wall and stays beyond it. Hence the lift is convex, its quotient is $N$, and its exterior half-spaces are disjoint. Two walls at positive distance give a perpendicular in the lift. Its unordered pair has trivial stabilizer since the midpoint is fixed.

Asymptotic walls correspond to annular cusps. See Frigerio \cite[\S2]{Frigerio}. Their reflections compose to a parabolic deck motion of the double. At infinity the walls bound a vertical strip. Other walls are hemispheres of diameter at most its width. The cusp lattice is reflection invariant. Adding a translation to its reflection gives a nonzero parallel period for a suitable choice. High in the strip the whole open band lies in our chamber, so any parallel period preserves it. The shortest one generates the strip stabilizer since a side exchange would fix a vertical line. Conversely in a deep reflection-invariant cusp neighborhood, the mirrors through the ideal point cut a horosphere in parallel lines. Transverse lattice translates and local finiteness give a first inward line, hence exactly one neighbor at each lifted puncture.

Put $n=-\chi(\partial N)$. Choose disjoint deep horocusps in the double, invariant as a family under reflection. A mirror meeting one preserves it, hence contains its ideal point at infinity. Truncating the vertical annuli leaves a compact surface. Gauss--Bonnet gives area $2\pi n$ in all. Each component has negative Euler characteristic, and $n$ is even since the punctures come in pairs.

\subsection{Shadows and first ties}
Use the hyperboloid with timelike norm $-1$. Let $n_P$ be the outward unit normal to a wall $P$. For a finite neighbor $F$ at distance $\ell$ with foot $z\in P$, put $u=\tanh(\ell/2)$. For an asymptotic neighbor $H$ put $k_H=n_P+n_H$ and normalize its strip to width one. Then
\[
 n_F=-\cosh\ell\, n_P+\sinh\ell\,z,\qquad
 -\ip{p}{k_H}=1/y(p)\quad (p\in P),
\]
where $y$ is height in the strip. The second identity gives the hyperbolic sine of the distance from $p$ to $H$. The first comes from parallel transport along the common perpendicular. In particular $-\ip{n_P}{n_F}=\cosh\ell$, including the limiting value one for $H$.

Project open exterior half-spaces onto $P$ along the rays
$p_r=\cosh r\,p-\sinh r\,n_P$. Their shadows are disjoint since a ray entering one never leaves it. The eventual sign of $\ip{p_r}{n_F}$ or $\ip{p_r}{n_H}$ gives a disk of radius $-\log u$ about $z$ or the horodisk $y>1$. In units of $2\pi$ their areas on the quotient surface are respectively
\[
       W(u)=\frac{(1-u)^2}{2u},\qquad \frac{L_i}{2\pi},
\]
where $L_i$ is the translation period in the unit strip. Indeed the disk stabilizer is trivial and the horodisk stabilizer acts by this period. The two feet count separately since no element reverses a perpendicular. Finiteness of boundary area gives only finitely many foot orbits for $u\le b<1$, since $W(u)\ge W(b)>0$.

Set $t=\tanh r$. Equating the signed distance to $P$ with that to a competitor shows that the first possible tie with $F$ occurs at $t=u\cosh d(p,z)$ and with $H$ at $2ty=1$. Local finiteness makes the first tie attained whenever it occurs at finite distance. Until then the normal stays in the lift and has a unique closest wall. Before the first tie the normal map is therefore injective downstairs. Countably many continuous inequalities define this measurable domain. Its volume factor is $\cosh^2 r\,dr=dt/(1-t^2)^2$ per unit of boundary area.

\subsection{An integrated collar estimate}\label{normal}
Let $q$ be the fraction of the total boundary area $2\pi n$ occupied by the unit-height horodisks.

\begin{lemma}\label{lem:flow}
Fix $0<T\le2/3$. If all feet have $u\ge a$, where $0\le a\le T$, and $q\le Q\le1$, then
\begin{equation}\label{normalbound}
 \frac{V}{2\pi}\ge\frac n2\left(\arcth T+\frac{T}{1-T^2}
             -2Q P_T(0)-2(1-Q)P_T(a)\right),
\end{equation}
where $P_T(u)=(T-u)^2/\big((1-u)^2(1-T^2)(1-uT)\big)$.
\end{lemma}
\begin{proof}
The unimpeded volume per unit area would be
$\int_0^T(1-t^2)^{-2}\,dt=(\arcth T+T/(1-T^2))/2$.
On a fundamental region the sum of the areas lost to the competing walls bounds the actual loss from above. Unfold each orbit, counting overlaps with multiplicity even outside the shadows. In one period of the cusp strip the region $y\ge1/(2t)$ has area $2tL_i$, even for $2t>1$. Integration costs $T^2/(1-T^2)=P_T(0)$ per unit shadow area. A foot with $u>T$ costs nothing. For $u\le T$ the lost disk has area $2\pi(t/u-1)_+$. Its integrated cost per unit shadow area is
\[
 \frac1{W(u)}\int_u^T\frac{t/u-1}{(1-t^2)^2}\,dt
 =P_T(u)-\frac{u}{(1-u)^2}
 \left(\arcth T-\arcth u-\frac{T-u}{1-uT}\right)
 \le P_T(u).
\]
The sign follows by the subtraction formula for $\arcth$. This estimate decreases in $u$. Indeed $y=(T-u)/(1-u)$ decreases from $T$ to zero and
\[
        P_T(u)=\frac{y^2(1-y)}{(1-T^2)(1-T)(1+T-y)} ,
\]
where the numerator increases with $y$ up to $2/3$. The shadows occupy at most the full boundary area. Replacing $q$ by $Q$ can only increase the charge.
\end{proof}

Taking $T=1/2$, $a=0$ and $Q=1$ in \eqref{normalbound} gives a bound that holds even when both ends of an annular cusp lie on the same boundary component. Since $n$ is positive and even,
\begin{equation}\label{eq:half}
 V\ge n\pi\arcth(1/2)=\frac{n\pi}{2}\log 3\ge\pi\log 3 .
\end{equation}

\begin{prop}\label{prop:boundary}
The boundary consists of two surfaces of area $2\pi$ each, either two pairs of pants or two once-punctured tori. At least one annular cusp is present.
\end{prop}
\begin{proof}
Since $2\pi\log 3>5.55$, \eqref{eq:half} forces $n=2$. Without annular cusps the two disks of each perpendicular give $W(u)\le1$, hence $u\ge2-\sqrt3>.26$. Taking $T=1/2$, $Q=0$ and $a=.26$ in \eqref{normalbound} gives
\[
 \frac V{2\pi}\ge\arcth(1/2)+\frac23-2P_{1/2}(.26)
 >\frac12+\frac1{24}+.344>\frac{5.55}{2\pi}.
\]
Thus an annular cusp is present. Its two ends account for two components, each of Euler characteristic $-1$. Since all annular cusps join these components, they have the same number of punctures. They are two pairs of pants or two once-punctured tori.
\end{proof}

Call the components positive and negative. Both sides of each unit strip have the same primitive period. Thus
\[
                   2p=\sum_i L_i,\qquad q=p/\pi
\]
on either component. This common period sum will be used for both surface types.

\subsection{Arcs and returns}
Count perpendiculars by unoriented deck orbits. One joining walls of the same sign is a \emph{return}. One joining opposite signs is a \emph{crossing}. Distinct lifted punctures on $P$ have distinct asymptotic neighbors $H,K$ of the opposite sign. These give a return with parameter $b$. If $g$ is the gap between their unit-height horodisks on $P$, then
\begin{equation}\label{gap}
 e^g=-\tfrac12\ip{k_H}{k_K}=\cosh^2(d(H,K)/2)=1/(1-b^2).
\end{equation}
For the first equality send the two punctures to zero and infinity. Their two reciprocal heights on the joining line have product $e^g$, equal to $-\ip{k_H}{k_K}/2$ in a null basis. A puncture has infinitely many lifts, since its cyclic stabilizer has infinite coarea. In particular each sign has a shortest return.

An \emph{arc} is an unordered pair of distinct lifted punctures of a wall modulo its surface group. The projected ends may agree. The arc need not be simple. Give an arc the number $\tau=e^{-g}=1-b^2$. A wall \emph{contacts} a pair of walls if it is asymptotic to both.

\begin{lemma}\label{lem:correspondence}
Fix a lift of a return. The arcs inducing that return on the opposite side correspond bijectively to the walls contacting both planes of the lift.
\end{lemma}
\begin{proof}
Move the two strip neighbors of an arc to the fixed lift. The move is unique, since a deck transformation stabilizing an unordered pair of disjoint nonasymptotic planes fixes the midpoint of their common perpendicular. The supporting plane becomes a contact wall. Moving that wall back to the chosen boundary lift recovers the arc up to the surface group. Every such contact gives an arc by taking the two asymptotic ends on it.
\end{proof}

\section{Packing on the two boundary surfaces}\label{period}
Let $m\le m_*$ be the two least return parameters, one for each sign. All terminating decimals in inequalities are exact rational numbers. We use $3.14159<\pi<3.14160$.
\subsection{Two packing inequalities}
Let $1/x$ be the least parameter of any finite perpendicular. Put
\[
        D=\sqrt{x^2+3}=E+E^{-1},\qquad E>1 .
\]
Thus $E^2+E^{-2}=x^2+1$ and $E\ge x$. For two distinct lifts of feet on the same wall, write $\ell_1,\ell_2$ for their lengths and $\delta$ for the distance between their other walls. Taking the inner product of the two normals in Section~\ref{planes} gives the distance $d_0$ between the feet,
\begin{equation}\label{dist}
        \cosh d_0=\frac{\cosh\ell_1\cosh\ell_2+\cosh\delta}
                            {\sinh\ell_1\sinh\ell_2}.
\end{equation}
For copies of the shortest perpendicular, the other walls have the same sign. Thus $\delta\ge\ell_1=\ell_2$ and $\cosh d_0\ge (x^2+1)/2=\cosh(2\log E)$. Use disks of radius $\log E$ at these feet.

In any unit strip on the base wall the foot of a perpendicular of length $\ell$ has height $\sinh\ell/(\cosh\ell+\cosh\delta')$, where $\delta'$ separates its other wall from the strip neighbor. This follows by pairing the normal with $k_H$. If a globally shortest perpendicular is a return, its height is at most $1/x$. If it is a crossing, its height is at most $x/(x^2+1)$, since $\delta'\ge\ell$. Scale the horodisk lengths by $x/E$ and $(x^2+1)/(xE)$ respectively. Each rescaled horodisk misses the foot disks because height increases by a factor of at most $E$ on a foot disk. Both scales are at most $x/\sqrt{x^2-1}$, using $E^2\ge x^2+1-x^{-2}$. Thus \eqref{gap} keeps the horodisks disjoint. Counting two feet or one on the base component gives
\[
  D+qx/E\le3\quad\text{or}\quad D/2+q(x^2+1)/(xE)\le2 .
\]
The first test holds separately on each component with $1/x$ its own least return parameter and $D,E$ recomputed. Indeed the other walls give a return on that same component, and $x/E\le1$ only shrinks the horodisks.
Completing squares gives the respective tests
\begin{equation}\label{tests}
 (E-3/2)^2+qx\le5/4,\qquad x(E-2)^2+2q(x^2+1)\le3x.
\end{equation}
The first can be used with $x=1/m$ or $x=1/m_*$. We keep $x$ for the reciprocal of the globally least parameter unless otherwise specified.

\begin{lemma}\label{lem:large}
At volume at most $5.55$ the period and shortest parameter satisfy
\begin{equation}\label{boost}
 q>.68,\qquad m>.6,\qquad m\ge.644\ \Longrightarrow\ q>.695 .
\end{equation}
\end{lemma}
\begin{proof}
The disk tests give $D\le4$ and hence $x\le\sqrt{13}$. Put $x_0=101/61$ and $x_1=71/33$. We first prove that for $x\ge x_0$,
\[
        q\le Q(x)=\min\{1.084-.244x,\ 1.226-.31x\}.
\]
The two lines meet at $x_1$, and $Q(x_0)=.68$.

\head{A shortest return.} In this case $D\le3$, so $x\le\sqrt6<5/2$. Since $E=(\sqrt{x^2+3}+\sqrt{x^2-1})/2>1.857$, the first test in \eqref{tests} gives
\[
 qx\le 5/4-(E-3/2)^2<1.123<xQ(x).
\]
For the last inequality use concavity of $xQ(x)$ and its values at $x_0$ and $5/2$. This estimate also works for the least return on either component separately.

\head{A shortest crossing.} We have $E\ge x+\delta$ with $\delta=.16$ on $[x_0,5/2]$ and $\delta=1/8$ on $[5/2,\sqrt{13}]$. Indeed $E^2\ge x^2+1-x^{-2}$, and $2\delta x+\delta^2+x^{-2}\le1$ by convexity and the endpoint values. The second test in \eqref{tests} therefore reduces the claim to
\[
 G_\delta(x)=x(x+\delta-2)_+^2+2(x^2+1)Q(x)-3x>0 .
\]
On $[x_0,1.84]$ the polynomial $G_{.16}$ is concave and positive at both endpoints. On $[1.84,x_1]$ and $[x_1,5/2]$ its two cubic pieces have second derivative at least two. At $d=2$ and $d=9/4$, respectively, direct substitution gives $G_{.16}(d)>.011$ and $|G_{.16}'(d)|<.011$. Thus
$G_{.16}(x)\ge G_{.16}(d)-G_{.16}'(d)^2/4>0$
on each piece. Finally $G_{1/8}$ is convex on $[5/2,\sqrt{13}]$ with value greater than $.016$ and positive derivative at $5/2$.

\head{The collar.} If $q\le.68$, then $q\le Q(X)$ for $X=\max\{x,x_0\}$. Set
\[
  r=1/(X-1),\qquad u=1/X,\qquad T=(r+2)/(r+4).
\]
With the loss function of Lemma~\ref{lem:flow}, put
\[
 B(T,u,Q)=\arcth T+\frac{T}{1-T^2}
 -2QP_T(0)-2(1-Q)P_T(u).
\]
Every foot has parameter at least $u$. Here $3/8\le r\le61/40$ and $u=r/(r+1)\le T\le2/3$, so \eqref{normalbound} gives $V/(2\pi)\ge B(T,u,Q(X))$.
Substitution gives $B=\tfrac12\log(r+3)+A-B_1r-Cr^2-I/(3r+4)-J/(r+3)$, with the following coefficients.
\begin{center}
\small\begin{tabular}{@{}lrrrrr@{}}
\toprule
$r$&$A$&$B_1$&$C$&$I$&$J$\\\midrule
$[3/8,33/38]$&$641/1000$&$213/1000$&$7/500$&$11/25$&$663/1000$\\
$[33/38,61/40]$&$2123/3375$&$137/1125$&$2/75$&$46/675$&$138/125$\\
\bottomrule
\end{tabular}
\end{center}
Each expression is concave. At $r=3/8,33/38,61/40$, replacing $\arcth T$ by $\sum_{j=0}^5 T^{2j+1}/(2j+1)$ gives lower bounds greater than $.8850,.8837,.8838$, respectively. This contradicts
\[
                V/(2\pi)\le5.55/(2\pi)<.8834 .
\]
Thus $q>.68$. Since $Q$ is decreasing with $Q(x_0)=.68$, applying the return estimate separately gives $1/m<x_0$, hence $m>.6$.

If a crossing is shortest, write $s=1/x$. The second test in \eqref{tests} gives
$1.36(1+s^2)<3s$, hence $s>.635$. It follows that $E<1.8$, so the same test gives $1.36(1+s^2)<2.96s$ and thus $s>.644$. Consequently if $m\ge.644$ every foot has parameter at least $.644$. Were $q\le.695$, the same six terms would give $V/(2\pi)\ge B(.66,.644,.695)>.885$, again a contradiction.
\end{proof}

\subsection{A product bound for two returns}
The following argument is local to one side. The minimum on that side may be the larger of the two. For the proof only, denote this local minimum by $\mu$.

\begin{lemma}\label{unique}
On a side whose least return parameter is $\mu$, fix a return realizing it. Every other return orbit has parameter $v$ with $\mu v>1/2$.
\end{lemma}
\begin{proof}
Suppose $\mu v\le1/2$. Then $.6<\mu\le1/\sqrt2<5/7$. Place disks of radius $-\log(ku)$ at both feet of each of these returns, with
\[
  (u,k)=(\mu,.9)\quad\text{or}\quad(v,h),\qquad h=.7(2-\mu).
\]
Shrink the horodisk lengths by $.9$. They miss the disks by the foot height bound $y\le u$ and $h\ge.9$. For two different lifted feet of parameters $u,w$ let $K$ be the product of their two factors. Their other walls are separated by at least the shortest return length. By \eqref{dist}, the disks fit if
\[
       (1-K)(1-Ku^2w^2)(1-\mu^2)
          \le K \mu^2 (1-u^2)(1-w^2).
\]
As $(1-Ku^2w^2)/((1-u^2)(1-w^2))$ increases in each variable, replace $v$ by $1/(2\mu)$. For clarity, set $s=\mu-.6$, so $0<s<1/8$. There are three checks.
\begin{itemize}
\item For two $\mu$-feet the condition reduces to $b(1-b)\ge.19$ with $b=.81\mu^2\in(.29,.41)$.
\item For one of each, cancel $1-\mu^2$. The difference of the right and left sides is
$.005039+.47943s+.026775s^2-.63s^3>0$.
\item For two $v$-feet multiply the original difference by $16\mu^4$. The result
\[
 h^2\mu^2(4\mu^2-1)^2-(1-h^2)(16\mu^4-h^2)(1-\mu^2)
\]
has degree six in $s$. The seven coefficients in ascending order are respectively greater than $.038$, $.27$, $.60$, $30$, $61$, $54$ and $20$.
\end{itemize}

This check includes pairs of different lifts of the same foot. The area of a disk of radius $-\log y$ is $\pi(y+1/y-2)$. There are four foot disks and the shrunken horodisks occupy fraction $.9q$. The area inequality gives, with $D(y)=y+1/y$,
\[
  5\ge D(.9\mu)+D(hv)+.9q\ge D(.9\mu)+D(h/(2\mu))+.9q>5 .
\]
For the strict inequality expand the two $D$ terms as $.9\mu+(10/9+.7)/\mu-.35+4/h-20/7$. Use $1/\mu\ge3-9\mu/4$, $1/h\ge15/7-(15/14)^2 h$, and $\mu>.6$. The resulting affine lower bound for the sum is increasing and exceeds $5.004$ at $\mu=.6$.
\end{proof}

\subsection{The geometry of a contact}
Let $P,P'$ be the walls of a return of parameter $u$, with foot $z$ on $P$. For any contact $Q_i$ put $k_i=n_P+n_{Q_i}$. Pairing with $n_{P'}$ gives $-\ip{z}{k_i}=1/u$. Consequently $e_i=u k_i-z$ is a unit vector in the Euclidean tangent plane to $P$ at $z$. For contacts $Q_i,Q_j$ with mutual return parameter $b_{ij}$, equation~\eqref{gap} gives
\begin{equation}\label{eq:chord}
       \norm{e_i-e_j}^2=\frac{4u^2}{1-b_{ij}^2}.
\end{equation}
In particular $b_{ij}\le\sqrt{1-u^2}$. If $u$ is a shortest parameter and the opposite minimum is at most $u$, then the contacts themselves form a shortest return. Indeed $u b_{ij}\le u\sqrt{1-u^2}\le1/2$, so Lemma~\ref{unique} excludes any other orbit. The vector $e_i$ determines $k_i$ and hence the contact wall.

Our goal is to find three such directions at one foot, as in Figure~\ref{fig:network}. By Lemma~\ref{lem:correspondence} it suffices to find three arcs on the opposite surface inducing the same shortest return.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=.90cm,line cap=round, every node/.style={font=\small}]
\coordinate (A) at (0,1.32); \coordinate (B) at (0,-1.32);
\coordinate (C) at (-1.85,-.26); \coordinate (D) at (.60,.05); \coordinate (E) at (1.95,-.26);
\foreach \i in {C,D,E}{\draw[teal,thick] (A)--(\i)--(B);}
\draw[rust,very thick] (A)--(B);
\foreach \i/\s/\p in {A/P/above,B/{P'}/below}{
 \fill[rust] (\i) circle(2.4pt) node[\p,rust] {$\s$};}
\foreach \i/\s/\p in {C/1/left,D/2/right,E/3/right}{
\fill[teal] (\i) circle(2.4pt) node[\p,teal] {$Q_{\s}$};}
\draw[->,ink!75,thick] (2.9,0)--(4.3,0) node[midway,above] {\footnotesize choose two};
\begin{scope}[shift={(6.5,0)}]
\coordinate (p) at (-.25,1.32); \coordinate (q) at (.15,-1.32);
\coordinate (m) at (-1.6,-.27); \coordinate (n) at (1.42,.23);
\fill[teal!7] (m)--(p)--(n)--(q)--cycle;
\draw[teal,thick] (m)--(p)--(n)--(q)--cycle;
\draw[rust,densely dashed,very thick] (m)--(n);
\draw[rust,very thick] (p)--(q);
\foreach \i/\s/\j in {p/P/above,q/{P'}/below,m/{Q_i}/left,n/{Q_j}/right}{
\fill[ink] (\i) circle(2.3pt) node[\j] {$\s$};}
\end{scope}
\end{tikzpicture}
\caption{A shortest return $P,P'$ and three common neighbors. Each of the six thin edges denotes tangency at infinity. Choosing two neighbors gives a tile with two opposite edges of positive length, marked by the solid and dashed diagonals on the right.}\label{fig:network}
\end{figure}

\section{Four arcs on a pair of pants}\label{seams}
Suppose both boundary components are pairs of pants. Name the cuffs $A,B,C$ using the annuli. The three half-periods $a\ge b\ge c$ match on the two sides. Put
\[
           p=a+b+c,\qquad t=1-m^2.
\]

\begin{prop}\label{prop:pants}
The half-periods satisfy $ab=ac=t$, and either $bc=t$ or $a^2/4=t$. Each sign has a unique shortest return of parameter $m$, and every lift of it has at least three common contacts.
\end{prop}

\begin{proof}
Consider the three seams and one arc with both ends at $A$. Their values of $\tau$ on each side are
\[
\begin{array}{c@{\qquad}cccc}
\toprule
\text{ends}&AB&AC&BC&AA\\
\tau&ab&ac&bc&a^2/4\\
\bottomrule
\end{array}
\]
Indeed, use the standard double ideal triangle $\HH^2/\Gamma(2)$, where $\Gamma(2)$ is the principal level-two group in $\PSL_2(\Z)$. Put $A$ at infinity and $B,C$ at $0,1$. The horodisk at infinity has height $1/a$. At $0,1$ the diameters are $b,c$ by inversion. The transformation $z\mapsto z/(2z+1)$ sends the first horodisk to one of diameter $a/4$ at $1/2$. Permuting the punctures gives the remaining seam.

\head{The largest entry.} Read the arcs on the surface opposite a return realizing $m$. Apply Lemma~\ref{unique} to the induced returns. For an entry with induced parameter $v\ne m$ it gives $mv>1/2$. Hence each entry either equals $t$ or is strictly less than $1-1/(4m^2)\le m^2$. Since $q>.68$, we have $p>2.135$. Thus some entry exceeds $1/2$. Otherwise $.71<a\le\sqrt2$ and $p\le a+1/a<2.135$ by convexity and the endpoint bounds. Such an entry is at most $t=1-m^2$, so $m^2<1/2$. By the preceding alternative it must equal $t$. Hence
\[
 t=\max(ab,a^2/4)>1/2.
\]
As all four entries have the same values on both surfaces, both signs attain $m$, in one return orbit each. Also $ab=t$. Otherwise $ab<m^2$ and $a=2\sqrt t$, giving $p<2\sqrt t+m^2/\sqrt t=\sqrt t+1/\sqrt t\le3/\sqrt2$.

\head{A second contact.}
By Lemma~\ref{lem:correspondence} different entries equal to $t$ give different common contacts of the same pair of walls. The unordered cusp labels distinguish the arcs, including the repeated label $AA$. By \eqref{eq:chord} any two such contacts themselves form a shortest return. Consequently, whenever two entries equal $t$, a maximal arc (one with $\tau=t$) on a wall $P$ has a second contact $K$ with its two strip neighbors.

Set $r=\sqrt{1-2m^2}$, so $t=r^2+m^2$. For a maximal arc choose coordinates on $P$ with the horodisk at infinity based at height one. The other horodisk has diameter $t$, say at $\xi$. For a second contact $K$, the foot $z$ of the shortest return $P,K$ has height $m$ in \emph{both} cusp charts, by the height formula in Section~\ref{period}. More explicitly, if the strip neighbor is $H$ then the chart height at $z$ is
\[
        \frac{\sinh d(P,K)}{\cosh d(P,K)+\cosh d(K,H)}\le m.
\]
Equality holds precisely for $K,H$ asymptotic. The two chosen neighbors realize equality. Thus
\begin{equation}\label{position}
 z=\xi+e+\ii m,\qquad e=\pm r,\qquad
 |z-\xi'|^2\ge t\quad\text{for every other horodisk of diameter }t .
\end{equation}
Indeed the change at $\xi$ is $z\mapsto-t/(z-\xi)$, up to a horizontal translation. Also, any distinct feet $z,z'$ of shortest returns, including translates, satisfy
\begin{equation}\label{apart}
        2m^2(\cosh d(z,z')-1)\ge t .
\end{equation}
This follows from \eqref{dist} with both lengths shortest. At equal height $m$ the left side is $|z-z'|^2$.

\head{Equality of the smaller half-periods.} Suppose $ac<t$. Then $ac<m^2$ and $p<a+1/a$. If $a^2/4<t$, then $.71<a<2m<\sqrt2$, which again gives $p<2.135$. So $a^2/4=t$ and $b=a/4$. The two entries $AB,AA$ give a second contact. Place $B$ at infinity. The two translates $\xi\pm2b$ in \eqref{position} imply $r\le b$. Therefore
\[
              2t-1\le b^2=t/4,\qquad t\le4/7 .
\]
Now $m\ge\sqrt{3/7}>.644$ and \eqref{boost} gives $p>.695\pi>2.183$. But $\sqrt2<a=2\sqrt{t}<1.512$ gives $p<a+1/a<2.183$. This proves $b=c$.

\head{Excluding a tie of just two arcs.} Assume neither $bc$ nor $a^2/4$ equals $t$. Then $b<m$ and $a<2m$. Expanding $(2m-a)(m-b)>0$ gives
\[
               p=a+2b<m+1/m,\qquad .6<m<2/3.
\]
Indeed $m\ge2/3$ would give $p<13/6$, contradicting \eqref{boost}. Consequently $r>1/3$ and
\begin{equation}\label{narrow}
                0<a-2r<2/3<\sqrt t.
\end{equation}
The lower bound follows from $am>ab=m^2+r^2\ge2mr$.
Place $A$ at infinity in the height-one chart. The two maximal seams end at $0,a$ and all their translates by $2a$. Choose one extra foot for each and translate the choices periodically (Figure~\ref{fig:diagonal}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \o in {0,7}{
 \draw[ink] (\o,0)--(\o+5.9,0);
 \draw[ink!45,dashed] (\o,1.13)--(\o+5.9,1.13);
 \foreach \j/\l in {1.2/0,4.5/a}{
 \draw[ink!40] (\o+\j,0)--(\o+\j,1.13);
 \fill[ink] (\o+\j,0) circle(1.7pt);
 \node[below] at (\o+\j,0) {$\l$}; }
}
\foreach \p in {2.29,3.41}{\fill[rust] (\p,1.13) circle(2.6pt);}
\draw[<->,rust] (2.29,1.43)--(3.41,1.43) node[midway,above] {$a-2r$};
\foreach \p in {9.29,12.59}{\fill[teal] (\p,1.13) circle(2.6pt);}
\draw[<->,teal] (9.29,1.43)--(12.59,1.43) node[midway,above] {$a$};
\node[rust] at (2.9,.46) {opposite offsets};
\node[teal] at (9.94,.46) {equal offsets};
\end{tikzpicture}
\caption{Offsets of the two feet in a period of length $2a$. Opposite offsets give a short gap. Equal offsets leave the diagonal translate in $\Gamma(2)$ to be tested.}\label{fig:diagonal}
\end{figure}

Opposite offsets would put two consecutive feet at distance $a-2r$ in the horizontal coordinate, contradicting \eqref{apart} and \eqref{narrow}. Reflect if necessary so both offsets are $r$. Divide all coordinates by $a$. The two feet are now $w=(r+\ii m)/a$ and $w+1$. In these standard coordinates, the surface group contains
\[
        g=\begin{pmatrix}1&-2\\2&-3\end{pmatrix}\in\Gamma(2),
             \qquad g(w+1)=\frac{w-1}{2w-1}.
\]
This differs from $w$, since the only upper half-plane solution of $2w^2-2w+1=0$ has equal real and imaginary parts, while $r<m$. Using $|w|^2=b/a$, \eqref{apart} gives
\[
 t\le m^2\frac{|2w^2-2w+1|^2}{(\Im w)^2}
      =(p-2r)^2-4m^2 .
\]
This is impossible. Put $\delta=2/3-m$. The secant bounds for $m+1/m$ and $\sqrt{1-2m^2}$ on $[.6,2/3]$ give $p<13/6+3\delta/2$ and $r>1/3+2\delta$. Therefore
\[
      0<p-2r<3/2-2\delta<\sqrt{1+3m^2}.
\]
The last inequality follows by squaring. This contradicts the preceding lower bound, since $t+4m^2=1+3m^2$. We obtain the asserted third equality and hence a third contact on each side.
\end{proof}

\begin{cor}\label{cor:periods}
Under the hypotheses of Proposition~\ref{prop:pants}, the three half-periods are $(2,2,2)/\sqrt7$ or $(4,1,1)/\sqrt7$.
\end{cor}
\begin{proof}
At the foot of a shortest return the three common contacts give distinct unit vectors. Any two contacts form a shortest return by \eqref{eq:chord} and Lemma~\ref{unique}. Thus these three vectors are equidistant on a unit circle and their squared mutual distance is three. It follows that $4m^2=3(1-m^2)$, whence $m^2=3/7$ and $t=4/7$. If $bc=t$ then $a=b=c=\sqrt t$. If $a^2/4=t$, then $a=2\sqrt t$ and $b=c=\sqrt t/2$.
\end{proof}

\section{Four marked centers on a punctured torus}\label{fan}
It remains to consider the case in which both boundary components are once-punctured tori. Following the two ends of each of two arcs gives the same three contacts as in the case of a pair of pants. The classification of gluings in Sections~\ref{tiles} and~\ref{cuts} will then exclude punctured tori.

\begin{prop}\label{prop:torus}
On either punctured torus there are three distinct arcs inducing the same shortest return of the opposite sign. Both signs have the same least return parameter $m$ and a unique shortest orbit.
\end{prop}
\begin{proof}
Fix one torus and denote the minimum on the opposite side by $u$. Normalize one end of an arc at infinity with its horodisk based at height one. If the other horodisk has diameter $\tau$, its induced return of parameter $v$ satisfies $\tau=1-v^2$ by \eqref{gap}. Call $\lambda=\tau^{-1/2}$ the decorated length. Two finite centers of diameters $d_1,d_2$ at separation $s$ have decorated length $s/\sqrt{d_1d_2}$ by inversion.

\head{Two maximal edges.}
Choose an ideal triangulation minimizing the sum of decorated lengths. Such a minimum exists. In a strip of width $2p$ only finitely many centers have diameter above a given positive lower bound, by horodisk disjointness. The two triangles of a punctured torus have the same three edge classes. Indeed, a self-pairing would leave a separate vertex cycle. Pairing the two triangles with one vertex cycle gives the usual parallelogram with a diagonal. All three edges can be flipped.

Write $x\ge y\ge z$ for the three reciprocal lengths. Flipping the last edge replaces $1/z$ by $z(x^{-2}+y^{-2})$. This is Ptolemy's identity, immediate from the center formula with one vertex at infinity. In the same normalization the vertical sides at a corner with adjacent reciprocals $x,y$ are $xy/z$ apart. At sufficiently large height $H$ the six corner intervals partition a horocycle of length $2p/H$. Multiplying by $H$ counts each of the three widths twice. Hence
\begin{equation}\label{flip}
 z^2(x^2+y^2)\ge x^2y^2,\qquad
 p=\frac{xy}z+\frac{xz}y+\frac{yz}x\le 2x+\frac{y^2}x\le 3x.
\end{equation}
For the first upper bound subtract the sum from its value at $z=y$. The difference is $(y-z)(x/y+y/x-x/z)\ge0$ by the flip inequality.

Now $p>2.135$ by \eqref{boost}. Thus $x>1/\sqrt2$. Its induced return satisfies $uv\le v^2=1-x^2<1/2$, so $v=u$ and this shortest orbit is unique. In particular $x^2=1-u^2$. Every arc has reciprocal length at most $\sqrt{1-u^2}$, so $x$ is maximal among all arcs on the surface. If $y<x$, the product test gives $y^2<1-1/(4u^2)\le u^2$. Then $p<x+1/x\le3/\sqrt2$, impossible. Thus $x=y$ on each surface.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,font=\small]
\fill[teal!7] (0,0)--(3.6,0)--(4.3,2.2)--cycle;
\fill[ink!5] (0,0)--(.7,2.2)--(4.3,2.2)--cycle;
\draw[teal,thick] (0,0)--node[below]{$A$} (3.6,0) (.7,2.2)--node[above]{$A$} (4.3,2.2);
\draw[ink,thick] (0,0)--node[left]{$C$} (.7,2.2) (3.6,0)--node[right]{$C$} (4.3,2.2);
\draw[rust,thick] (0,0)--node[above left=-1pt]{$B$} (4.3,2.2);
\foreach \i in {(0,0),(3.6,0),(4.3,2.2),(.7,2.2)} {\fill[ink] \i circle(1.6pt);}
\draw[ink!60,-{Stealth[length=2.3mm]}] (5.05,1.1)--(6.54,1.1);
\begin{scope}[shift={(8.84,1.1)}]
\draw[ink!40] (0,0) circle(1.08);
\foreach \a/\t/\l/\col in {0/A/s/teal,60/B/z/rust,120/C/z/ink,180/A/s/teal,240/B/z/rust,300/C/z/ink}{
 \draw[\col] (0,0)--(\a:1.08);
 \fill[\col] (\a:1.08) circle(1.5pt);
 \node[\col] at (\a:1.35) {$\t$};
 \node at ({\a+30}:.68) {$\l$};
}
\end{scope}
\end{tikzpicture}
\caption{The two triangles of the punctured torus and the link of the puncture. The edges $A,B$ have reciprocal length $x$, and $C$ has reciprocal length $z$. The corner widths are $s=x^2/z$, $z$ and $z$.}\label{fig:torus}
\end{figure}
\head{Counting maximal arcs.} Write $x=\sqrt{1-m^2}$ on the torus whose own returns start at $m_*$ and $X=\sqrt{1-m_*^2}$ on the other. Write $z$ for the third reciprocal on the first torus. Formula~\eqref{flip} gives
\[
         p=s+2z,\qquad s=x^2/z\le2z,\qquad p\le3X\le3x.
\]
If $z<x$, then $p<3x$, since $3x-p=(x-z)(2-x/z)>0$. Every maximal unoriented arc contributes two distinct centers in one period at infinity. Otherwise a deck map would exchange its ends and fix the midpoint of the gap between its horodisks. Any two centers of diameter $x^2$ have separation at least $x$, by the center formula and maximality. Thus $p<3x$ permits only two maximal arc classes. They are exactly the two exhibited by our triangulation.

\head{A foot on each maximal arc.} Take walls $P,P'$ lifting a shortest $m_*$-return. The two maximal arcs on the other torus give two distinct common contacts $R,S$. Put $v$ equal to the parameter between $R,S$. The squared distance between their unit directions at the foot on $P$ is $4m_*^2/(1-v^2)$ by \eqref{eq:chord}. It is at most four. Hence
\[
        mv\le m_*v\le m_*\sqrt{1-m_*^2}\le\tfrac12.
\]
It follows that $R,S$ form a shortest $m$-return. Apply Lemma~\ref{lem:correspondence} in reverse. The two different contacts $P,P'$ of $R,S$ give two different maximal arcs on the first torus. Each now carries a foot of the $m_*$-return, one coming from $P$ and one from $P'$. Consequently, if $z<x$, both maximal arcs in the triangulation carry such feet.

\head{The four centers.} The six oriented ends of the three edge classes occur as $ABCABC$ around the puncture, as in Figure~\ref{fig:torus}. Choose the order so $A,B$ are maximal. The successive gaps between centers in a period are $s,z,z,s,z,z$. Suppressing the two ends of $C$ leaves
\[
             0,\qquad s,\qquad p,\qquad p+s
                       \pmod {2p}.
\]
The two centers belonging to either one of the maximal arcs differ by $p$. This half-period exchanges its two ends.

\head{The offsets.}
Suppose $z<x$. The local product test gives $z<m$. Set $r=\sqrt{1-m^2-m_*^2}>0$, so $m_*^2+r^2=x^2$. In the height-one chart of an arc from $\infty$ to $\xi$ the associated $m_*$-foot has height $m_*$ in \emph{both} end charts, since $P'$ contacts both $R$ and $S$. Indeed the height in the first is
\[
     \frac{\sinh d(P,P')}{\cosh d(P,P')+\cosh d(P',R)}=m_*.
\]
The change of oriented chart is $w\mapsto \xi'-x^2/(w-\xi)$ up to choosing the origin. The second height condition says $|w-\xi|^2=x^2$. Thus the foot has offset $+r$ or $-r$ from $\xi$, and its offset after reversal is the negative. Use the chosen foot at both ends of each arc and repeat periodically, as in Figure~\ref{fig:period}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[ink] (0,0)--(14.22,0);
\draw[ink!50,densely dashed] (0,1.13) node[left,ink] {$m_*$}--(14.22,1.13);
\foreach \j/\v/\w in {.55/0/A,3.35/s/B,6.85/p/A,9.65/{p+s}/B,13.15/{2p}/A}{
 \draw[ink!35] (\j,0)--(\j,1.13);
 \fill[ink] (\j,0) circle(1.7pt);
 \node[below=1pt] at (\j,0) {$\v$};
 \node[teal,above] at (\j,1.38) {$\w$}; }
\foreach \j in {5.10,11.40}{\draw[ink!50] (\j,-.08)--(\j,.08) node[below=5pt] {$C$};}
\foreach \x/\d in {.55/.82,3.35/.82,6.85/-.82,9.65/-.82,13.15/.82}{
 \draw[-{Stealth[length=2mm]},thick,teal] (\x,1.13)--({\x+\d},1.13);
 \fill[rust] ({\x+\d},1.13) circle(2pt); }
\draw[{Stealth[length=1.7mm]}-{Stealth[length=1.7mm]},rust] (4.17,.57)--(6.03,.57)
 node[midway,below=1pt,font=\footnotesize] {$2z-2r$};
\end{tikzpicture}
\caption{The centers of the maximal arcs in a period. Reversal exchanges the two ends of $A$ and the two ends of $B$, changing each offset to its negative. One possible choice is shown.}\label{fig:period}
\end{figure}

The inequalities
\[
  2r\le \frac{m_*^2+r^2}{m_*}<s\le2z<2m
\]
place the feet in the same order as their centers. Some cyclically consecutive maximal centers have offsets $+r,-r$. Their feet are distinct and at horizontal separation at most $2m-2r$. On the other hand equation~\eqref{dist} gives
\[
    |\Delta|^2=2m_*^2(\cosh d_{\rm feet}-1)\ge 1-m_*^2=X^2 .
\]
Here the other two walls are distinct because a fixed pair of planes has a unique perpendicular.

\head{Incompatible separations.} We show $2m-2r<X$. If $m<.644$, then $r^2>1/2-.644^2=.292^2$, so $2m-2r<.704<1/\sqrt2<X$. Otherwise $3X\ge p>2.18$. Also $x^2/z+2z$ increases for $z\ge x/\sqrt2$, so $p<x^2/m+2m=m+1/m$. Since $.66+1/.66<2.18$, we obtain $m<.66$.
 Now $X>.726$ and $r^2=X^2-m^2>.3^2$, giving $2m-2r<.72<X$ as claimed. This contradicts the separation of the feet. Thus $z=x$.
Since $z=x$, we have $p=3x\le3X\le3x$. Thus $x=X$ and $m=m_*$. The third edge on the other side is maximal as well.
\end{proof}

\section{Three tetrahedra and two gluings}\label{tiles}
\subsection{The return length}\label{unit}
In either case, by Proposition~\ref{prop:pants} or~\ref{prop:torus}, each sign has a unique shortest return of parameter $m$, with at least three common contacts at every lift. As in the proof of Corollary~\ref{cor:periods}, every pair among these contacts has parameter $m$. Thus any three contact directions form an equilateral triangle of squared side length three. By \eqref{eq:chord},
\begin{equation}\label{eq:forced}
                 \frac{4m^2}{1-m^2}=3,\qquad m^2=\frac37,
                 \qquad\cosh\ell=\frac52 .
\end{equation}
A fourth direction with the same distances is impossible in a plane.

\subsection{The tile}
Let $P,P'$ be the two walls of a shortest return. Choose two of their three common neighbors. They form a shortest return of the other sign, so the construction is symmetric in the pairs. Their four normals, ordered in pairs, have Gram matrix
\[
 G=\begin{pmatrix}
 1&-5/2&-1&-1\\ -5/2&1&-1&-1\\
 -1&-1&1&-5/2\\-1&-1&-5/2&1
 \end{pmatrix}.
\]
Its eigenvalues are $7/2,7/2,1/2,-7/2$. In particular these normals form a basis, and the four walls are determined up to isometry.

For these four normals put
\[
 \mathcal T=\left\{x\in\HH^3:\ x=\sum c_i n_i,\quad
  c_i\ge0,\quad\ip{x}{n_i}\le0\ \text{for each }i\right\}.
\]
This is a truncated tetrahedron with two perpendicular segments as opposite edges. In Klein coordinates the untruncated vertices are $(\pm\sqrt2,0,1/\sqrt7)$ and $(0,\pm\sqrt2,-1/\sqrt7)$. Indeed the vectors $\sqrt{7/8}\,(1,v_i)$ for these four points $v_i$ have Gram matrix $G$. The four mixed edges meet the sphere at their midpoints.
\begin{lemma}\label{lem:tile}
The sets $\mathcal T$ tile the lifted manifold. There are exactly three tile orbits.
\end{lemma}
\begin{proof}
For a tile write $w=\sum n_i$ and $f_w(x)=-\ip{w}{x}$. Then
\[
      \ip{w}{w}=-14,\qquad
      f_w(n_i)=7/2,\qquad f_w(n_R)\ge4
\]
for any unchosen wall $R$. In fact $-\ip{n_i}{n_R}\ge1$ for every $i$. The sum $w$ points to the future because it pairs negatively with an interior point of the chamber. Hence $w/\sqrt{14}$ is a point of the tile.

For $x=\sum c_i n_i$ in the tile, $\ip{x}{n_R}\le-\sum c_i<0$ for any other wall. Thus the tile lies in the lift. Also $f_w(x)\le f_{w'}(x)$ for every tile, strictly if some $c_i>0$ belongs to an unshared normal. This is the Voronoi inequality for the centers $w/\sqrt{14}$.

Conversely minimize $f_w(x)$ at $x$ in our lift. It sums four nonnegative hyperbolic sines of distances to walls, so local finiteness ensures a minimum and local finiteness of the cells. Expand $x$ in the minimizing basis. Omitting $n_i$ leaves a shortest pair and one common neighbor. The other completion of this triple gives
\[
             0\le f_{w'}(x)-f_w(x)= c_i\big(f_{w'}(n_i)-7/2\big).
\]
The factor is positive, so $x$ lies in the tile. All minimizing tiles share its positive coefficients. Their support contains a whole return pair, since for one normal of each sign the squared norm is $(s-t)^2\ge0$. Three supporting normals give two incident tiles. Two give three tiles around the return edge, pairwise sharing faces. This describes all identifications, including at the truncations.

Move the positive pair to a fixed lift. This is possible and unique by the single shortest orbit and trivial pair stabilizer. The omitted neighbor has three choices. Thus $V=3\Vol\mathcal T$.
\end{proof}

\subsection{Face identifications}
Label the endpoints of one lift of each return by $A_0,A_1$ and $B_0,B_1$, respectively. Triviality of each pair stabilizer makes the transported labels well defined on every lift. Each return edge sees each of the three tiles once. Number the tiles in cyclic order around $A$. Since there are only three, we can choose the direction around $B$ to give the same order $0,1,2$, independently of the endpoint labels. Around $A$ the outgoing face of tile $i$ has spanning normals $A_0,A_1,B_{b_i}$. It glues to $A_0,A_1,B_{1-b_{i+1}}$ in tile $i+1$ in this order. Define $a_i$ by interchanging $A,B$.

Write $\epsilon_i$ for the orientation of the vertex order $A_0,A_1,B_0,B_1$. The two glued faces omit $B_{1-b_i},B_{b_{i+1}}$ respectively. Opposite induced orientations imply that $\epsilon_i(-1)^{b_i}$ is constant, and likewise for $a_i$. Swapping one pair of labels if needed makes $a_i=b_i$. Up to cycling and simultaneous complementation only $000$ and $001$ remain.

Three shared normals span a timelike three-space. Their images determine the isometry on the face, and the two possible extensions exchange the choices of side. The relabelings preserve $G$. Thus tile isometries for matching words descend and agree on common faces. They preserve distance because each compact lifted segment divides into finitely many pieces in tiles, and the same holds for the inverse. There are at most two isometry types.

\section{The two realizations in the magic manifold}\label{cuts}
The combinatorial analysis gave at most two possible isometry types, without prescribing which surfaces occur on their boundary. We now exhibit two examples and distinguish them by a topological invariant.

\subsection{The disk cut and the volume}
The three-chain link has a spanning disk for each component pierced once by each of the other two components. See Kin \cite[Figure~1 and \S2.4]{Kin}. Every essential simple closed curve on the punctured disk is cuff-parallel with nontrivial image, so the loop theorem gives incompressibility. By Adams' theorem \cite{Adams} it can be isotoped to a totally geodesic one. Cutting along it preserves volume and leaves the manifold connected, since a transverse loop on a cusp torus intersects it once. Each cusp becomes an annular cusp joining the two sides.

By Section~\ref{sec:value}, $\Vol D=\VM<5.55$. Applying Lemma~\ref{lem:tile} to $D$ gives $3\Vol\mathcal T=\VM$. Since the Gram matrix fixes the tile up to isometry, every manifold in the range of Theorem~\ref{thm:boundary} with volume at most $5.55$ has this same volume.

\subsection{The central cut}
The disks have distinct slope triples, each with a longitude on one cusp and meridians on the others. The cyclic link symmetry induces an isometry by rigidity. It cycles these three geodesic pants, since a lift is determined by the limit circle of its subgroup. By Yoshida \cite[Lemma~3.15]{Yoshida}, there is exactly one more embedded geodesic pair of pants. This central pair of pants is invariant. Its three ends are permuted with the three cusps, so each cusp receives one end. Its cut again satisfies the hypotheses.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:boundary}]
For each cut $X$, the regluing induces an injection $H_1(X)\to H_1(\Mg)$ over $\Z$ and over $\F_3$. In Mayer--Vietoris the preceding arrow is the difference of the maps from the same oriented pants. They agree on the cuffs by the cusp annuli, hence on all of $H_1$.

In a disk cut two cuffs are independent meridians. For the central pants orient the cuffs by the surface. Choose meridians cyclically. The common linking number is $\epsilon=\pm1$ by Kin \cite[Figure~1]{Kin}. A primitive slope $r\mu_1+t\lambda_1$ gives $(r,s,s)$ in meridian coordinates, with $s=\epsilon t$. The order-three symmetry preserves the pants orientation, so summing cyclically gives $r=-2s$ and hence $|s|=1$. The cuff classes span a plane over $\Q$ but just a line over $\F_3$. This rank is intrinsic. On each end the image in $H_1(X;\F_3)$ of a product neighborhood is the core line, unchanged under further truncation. Any homeomorphism permutes the ends and takes a neighborhood basis to a cofinal one, so it preserves the dimension of the span of these lines. Thus $D$ and $C$ are distinct even as unmarked topological spaces. Since these two examples exhaust the possibilities in Section~\ref{tiles}, no punctured-torus boundary occurs in this volume range.
\end{proof}

\begin{cor}\label{glue}
For every $N$ in Theorem~\ref{thm:boundary} with $\Vol N\le5.55$, regluing its two boundary components by the orientation-reversing isometry matching the annular cusps gives $\Mg$.
\end{cor}
\begin{proof}
Each cut admits such a regluing. The map is unique since a pair of pants is the double of an ideal triangle and an isometry is determined by its orientation and its cusp permutation.
\end{proof}

\section{The sutured minimum and the three-cusp minimum}\label{sut}
We now deduce Theorem~\ref{thm:minimum} from Theorem~\ref{thm:boundary}. The first step is to identify the sutured manifold of \cite[Figure~1]{Zhang} with the disk cut. We also explain which boundary conventions enter the reduction.

Let $(N,\gamma)$ be a compact oriented sutured manifold, with annular
and toral sutures and horizontal sides $R_+$ and $R_-$. We take the
volume of $N\setminus\gamma$ in a complete finite-volume hyperbolic
metric with totally geodesic horizontal boundary. We use tautness
in the sense of Juh\'asz \cite[Definitions~2.1 and~2.6]{Juhasz}. Thus $N$ is
irreducible and the oriented surface $R(\gamma)=R_+\cup R_-$ minimizes
the Thurston norm in $H_2(N,\gamma;\Z)$. For acylindricity we use
Zhang's condition \cite[Definition~3.1]{Zhang} that $N$ be atoroidal
and that every essential annulus with boundary on the horizontal sides
be parallel into a suture, with its rims allowed to move on those sides.

\begin{cor}[Sutured minimum]\label{sutcor}
Among connected acylindrical taut sutured manifolds with this metric
and nonempty horizontal boundary, the pair in Zhang's
Figure~1 \cite{Zhang} realizes the minimum $\VM$. Up to isometry
allowing orientation reversal and interchange of the sides, the disk
cut and the central cut are the only two underlying geodesic
manifolds at the minimum.
\end{cor}

\subsection{Recognizing the disk in the diagram}\label{figlink}
The point of the identification is to keep track of the annulus
separating the two copies of the spanning disk. Figure~\ref{fig:disk}
shows how this annulus and the two strands appear after cutting.

Put $\zeta=e^{2\pi i/3}$. In $\C\times\R$ take the three curves
\[
 C_j=\{(\zeta^j(x-i\sqrt3\,y),-y(x-2)):(x-8)^2+3y^2=52\},
 \qquad j\in\Z/3\Z .
\]
Their projections are circles of radius $\sqrt{52}$ with centers
$8\zeta^j$. The three disks have no common point. At the two crossings
of $C_j$ with $C_{j+1}$ the distances from the origin are $2$ and $6$
and the heights of $C_j$ minus those of $C_{j+1}$ are $-2$ and $6$,
respectively. These are the three alternating clasps of the chain.
We allow reflection of the entire picture.

Extend the height function of $C_1$ over its projected disk by the
same formula. To count piercings, use coordinates $(r,s)$ along and
normal to the angular bisector of two adjacent centers, with $s$
increasing toward $C_{j+1}$. The difference of the two graph heights
is $(r^2-4r-s^2)/2$. On the arc of either circle inside the other disk,
\[
 2\le r\le6,\qquad |s|=\sqrt{52-(r-4)^2}-4\sqrt3 .
\]
The height difference is negative for $2\le r\le4$ and then increases
strictly through a simple zero. Thus each of the other two components
pierces the spanning disk exactly once.

\begin{figure}[htbp]
\centering
\begingroup
\definecolor{fLeft}{HTML}{123A61}
\definecolor{fRight}{HTML}{BE4E28}
\definecolor{fAxis}{HTML}{00796D}
\definecolor{fGrey}{HTML}{54697C}
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[x=1.29cm,y=1.29cm,line cap=round,line join=round,
 strand/.style={line width=1.42pt},bridge/.style={strand,preaction={draw=white,line width=4.8pt}},
 frame/.style={draw=fGrey!60,line width=.65pt},tag/.style={font=\footnotesize},
 header/.style={font=\sffamily\bfseries\small,text=fLeft},
 fmkt/.style={font=\scriptsize,inner sep=1.1pt,fill=white,text=fGrey}]
\begin{scope}[yshift=-.24cm]
  \coordinate (O) at (0,0);
  \coordinate (L) at (210:.92);
  \coordinate (M) at (90:.92);
  \coordinate (R) at (330:.92);
  \def\rad{.82928}
  \fill[fAxis!9] (M) circle[radius=\rad];
  \draw[strand,fLeft] (L) circle[radius=\rad];
  \draw[strand,fRight] (R) circle[radius=\rad];
  \draw[strand,fAxis] (M) circle[radius=\rad];
  \foreach \ang/\len/\own/\col in {
    150/.23/M/fAxis,150/.69/L/fLeft,30/.23/R/fRight,
    30/.69/M/fAxis,270/.23/L/fLeft,270/.69/R/fRight}{
    \begin{scope}
      \clip (\ang:\len) circle[radius=.122];
      \draw[bridge,\col] (\own) circle[radius=\rad];
    \end{scope}}
  \node[tag,fAxis] at (M) {$C_1$};
  \node[tag,fLeft] at (L) {$C_0$};
  \node[tag,fRight] at (R) {$C_2$};
\end{scope}
\node[header] at (0,-1.88) {The three clasps};
\newcommand{\corestrands}{%
  \draw[strand,fLeft] (-1,.60) .. controls (-.52,.60) and (-.12,.55) .. (-.12,.32)
    -- (-.12,-.32) .. controls (-.12,-.55) and (-.52,-.60) .. (-1,-.60);
  \draw[strand,fRight] (1,.60) .. controls (.49,.60) and (.41,.32) .. (-.12,.32)
    .. controls (-.79,.32) and (-.79,-.32) .. (-.12,-.32)
    .. controls (.41,-.32) and (.49,-.60) .. (1,-.60);
  \begin{scope}
    \clip (-.12,.32) circle[radius=.121];
    \draw[bridge,fLeft] (-1,.60) .. controls (-.52,.60) and (-.12,.55) .. (-.12,.32)
       -- (-.12,-.32);
  \end{scope}
  \begin{scope}
    \clip (-.12,-.32) circle[radius=.121];
    \draw[bridge,fRight] (-.12,.32)
      .. controls (-.79,.32) and (-.79,-.32) .. (-.12,-.32)
      .. controls (.41,-.32) and (.49,-.60) .. (1,-.60);
  \end{scope}
  \node[fmkt] at (.07,.15) {$P$};
  \node[fmkt] at (.07,-.15) {$Q$};
}
\begin{scope}[xshift=5.79cm]
  \draw[frame,rounded corners=5pt] (-1.65,-1.25) rectangle (1.65,1.25);
  \draw[fGrey!45,dashed] (-1,-1.2)--(-1,1.2) (1,-1.2)--(1,1.2);
  \draw[strand,fLeft] (-1.65,.60)--(-1,.60) (-1.65,-.60)--(-1,-.60);
  \draw[strand,fRight] (1.65,.60)--(1,.60) (1.65,-.60)--(1,-.60);
  \corestrands
  \foreach \x/\y/\col/\name in {-1.65/.60/fLeft/{0^-},-1.65/-.60/fLeft/{0^+},
      1.65/.60/fRight/{2^+},1.65/-.60/fRight/{2^-}}{
    \fill[\col] (\x,\y) circle (1.8pt);
    \node[tag,\col] at ({.856*\x},{1.37*\y}) {$\name$};}
  \node[header] at (0,-1.88) {Before the turn};
\end{scope}
\begin{scope}[xshift=11.45cm]
  \fill[fRight!5,rounded corners=5pt] (-1.65,-.05) rectangle (1.65,1.25);
  \fill[fLeft!5,rounded corners=5pt] (-1.65,.05) rectangle (1.65,-1.25);
  \draw[frame,rounded corners=5pt] (-1.65,-1.25) rectangle (1.65,1.25);
  \draw[fGrey!55,dashed] (-1.65,0)--(1.65,0);
  \corestrands
  \draw[strand,fLeft] (-1,.60) .. controls (-1.23,.93) and (-1.42,.93) .. (-1.65,.60)
    (-1,-.60) .. controls (-1.23,-.93) and (-1.42,-.93) .. (-1.65,-.60);
  \draw[strand,fRight] (1,-.60) .. controls (1.25,-.25) and (1.40,.25) .. (1.65,.60);
  \draw[bridge,fRight] (1,.60) .. controls (1.25,.25) and (1.40,-.25) .. (1.65,-.60);
  \node[fmkt] at (1.10,.14) {$R$};
  \foreach \x/\y/\col/\name in {-1.65/.60/fLeft/A,-1.65/-.60/fLeft/C,
      1.65/.60/fRight/B,1.65/-.60/fRight/{E_*}}{
    \fill[\col] (\x,\y) circle (1.8pt);
    \node[tag,\col] at ({.925*\x},{1.69*\y}) {$\name$};}
  \node[header] at (0,-1.88) {After the turn};
\end{scope}
\end{tikzpicture}}\par
\endgroup
\caption{The three-chain up to reflection, the slit along the disk
spanning $C_1$, and the resulting two-strand tangle. The separating
annulus comes from $C_1$. The other two annuli encircle the strands.
Compare \cite[Figure~1]{Zhang}.}\label{fig:disk}
\end{figure}

Subtract the disk's graph height on each vertical line and compactify
the projection plane by the point at infinity. The resulting sphere
consists of the spanning disk and a complementary disk $F$. Slitting
along the spanning disk gives two half-balls joined along $F$. Each
short end of a strand over the spanning disk cobounds a vertical strip
with its copy of the disk. The strips for distinct components lie over
disjoint lenses, and those for the same component lie on opposite
sides. Slide the ends along the strips to a collar of their exits and
compress the remaining arcs normally toward $F$, preserving their
crossing order. This gives the middle diagram of Figure~\ref{fig:disk}.

The superscripts record the signs of the heights at the exits, which
occur in cyclic order $0^-,0^+,2^-,2^+$ along $C_1$. From $0^-$ to
$0^+$ the left strand passes over at the inner crossing $P$ and then
under at the outer crossing $Q$. From $2^-$ to $2^+$ the right strand
meets $Q$ before $P$.

To display both copies of the disk, write the ball as
$[-2,2]\times\{(v,w):v^2+w^2\le4\}$, with $u$ along the interval
and $w$ toward the viewer. Place the tangle in
$|u|\le1$, $v^2+w^2\le1$ except for straight tails parallel to the
$u$-axis. Take their $(v,w)$ coordinates to be $\pm(a,-a)$ on the
left and $\pm(a,a)$ on the right, where $a=1/2$. Fix $u$ and apply
\[
 v+iw\longmapsto\frac{1-t+it}{|1-t+it|}(v+iw),\qquad
 t=\max\{0,|u|-1,\sqrt{v^2+w^2}-1\}.
\]
The modulus is unchanged, so conjugating the factor gives the inverse.
On the boundary the new vertical coordinate is $-w$, placing the two
copies of the disk at the top and bottom. The projected separation on
the left is $2a/|1-t+it|$, while the signed separation on the right is
$2a(1-2t)/|1-t+it|$. Thus only the right tails cross, at $t=1/2$ with
$2^+$ over $2^-$. Read from the top, the crossings are
$P_{\rm over},Q_{\rm under}$ on the left and
$R_{\rm under},Q_{\rm over},P_{\rm under},R_{\rm over}$ on the right.
This is the tangle in \cite[Figure~1]{Zhang} with its separating
annulus. Drilling the strands gives the two remaining annuli.

\begin{proof}[Proof of Corollary~\ref{sutcor}]
On an annular suture the ambient boundary orientation gives opposite
classes on the two rims. The oriented horizontal surfaces induce the
same suture class on those rims. Thus one rim lies on $R_+$ and the
other on $R_-$. In particular the two rims lie on distinct horizontal components. The signs give a two-coloring of the graph with horizontal components as vertices and annular cusps as edges. Theorem~\ref{thm:boundary} requires only the absence of loops in this graph. It gives the lower bound and limits
equality to the two cuts. It remains to check that both are admissible.

Section~\ref{figlink} identifies the pictured pair with the disk cut.
There is also a homological check of the distinction from the central
cut. Restore the two strand neighborhoods to the tangle exterior in
the ball. Each neighborhood is contractible and meets the exterior
in an annulus. Since the ball has trivial first and second homology,
Mayer--Vietoris identifies the direct sum of the first homologies of
the two annuli with the first homology of the exterior. In particular
the two meridians are independent modulo three.

\head{Tautness.}
Truncate the three annular ends of either cut. The convex lift gives
irreducibility and injectivity of the fundamental groups of the two
horizontal pairs of pants. Orient the three annular cores by the cuffs
of $R_+$. By Section~\ref{cuts} their sum generates all rational
relations among their classes in $H_1(N)$. Exactness of
\[
 H_2(N,\gamma;\Z)\xrightarrow{\ \partial\ }H_1(\gamma;\Z)
                    \longrightarrow H_1(N;\Z)
\]
therefore gives $\partial[S]=(d,d,d)$ for each connected oriented
surface $S$ with boundary in $\gamma$, for some integer $d$.
An embedded circle in an annulus has degree $0$ or $\pm1$. If $S$
is embedded and $d\ne0$, it has at least $3|d|$ boundary curves, so
\[
                  -\chi(S)\ge3|d|-2\ge |d|.
\]
For a disconnected representative we sum the nonnegative
complexities $\max(0,-\chi(S))$ of its components and use the triangle
inequality for the degrees. Hence the norm of $n[R_+]$ is at least
$|n|$, attained by parallel copies with the appropriate orientation.
The oriented boundary of $N$ gives $[R_+]-[R_-]=0$ relative to
$\gamma$. Thus $R(\gamma)$ represents $2[R_+]$ and has norm two.

\head{Acylindricity.}
The cut embeds on fundamental groups in $\Mg$, since its lift is
convex. A rank-two abelian subgroup would be peripheral in $\Mg$.
At its fixed point the lifts of the cutting surface meet a sufficiently
high horosphere in parallel lines. An invariant chamber has this
point in its ideal boundary and lies between consecutive planes
through it. A lattice of translations preserving that strip has rank
at most one. This proves atoroidality.

Let $A$ be a properly embedded incompressible annulus with boundary
in the interiors of the horizontal surfaces. Each rim is cuff-parallel.
The rims determine the same cusp in $\Mg$ because their classes are
conjugate up to inversion and a parabolic has a unique fixed point.
There is one cuff from each horizontal surface at that cusp. Thus the
rims cobound an annulus $B$ in the boundary of $N$, either on one
side or across the suture. The union $A\cup B$ is a torus, since the
opposite identification would make twice the nonzero rational core
class vanish. Push this torus into the interior. It compresses by the
loop theorem, so by irreducibility it bounds a solid torus or lies
in a ball. The nonzero core class excludes a ball. Restoring the
collar gives a solid torus between $A$ and $B$.

The common slope has winding number one in absolute value in this
solid torus. Indeed, any root of the core element in $\pi_1(\Mg)$
preserves its parabolic fixed point and hence belongs to the
corresponding cusp lattice. The cuff is a primitive slope there.
Consequently the solid torus gives a parallelism of $A$ to $B$.
In the first case the annulus is already parallel into a horizontal
side. In the second, sliding the rims in the horizontal surfaces gives
the required parallelism into the suture.
\end{proof}

\subsection{Conventions and scope}\label{scope}
Zhang \cite[Conjecture~1.4]{Zhang} asks for \emph{a} minimizer.
With the relative norm and the geometric hypotheses above, the two
cuts rule out the uniqueness proposed in Zhang's thesis
\cite[Conjecture~2.1.4]{Thesis}. Here the choice of relative group
matters. A horizontal face pushed slightly into $N$ represents zero
in $H_2(N,\partial N)$. Applying the condition on null subcollections
in \cite[Definitions~1.2.5 and~1.2.12]{Thesis} literally in that group
would exclude the face itself.

\head{Empty horizontal boundary.}
Agol and Zhang \cite[Remark~2.21]{AZ} allow $\gamma=\partial N$ for
toral boundary, with $R_\pm=\varnothing$. If empty horizontal surfaces
count as taut, the proposed minimum fails for this larger class.
For example, mark the entire boundary torus of the figure-eight knot
exterior as a suture. The exterior is irreducible and atoroidal. The
horizontal annulus test is vacuous and both empty surfaces have norm
zero. Its interior consists of two regular ideal tetrahedra of total
volume $2.02988\ldots$ \cite[page~84 of the PDF]{Purcell}.

\head{Mapped annuli.}
The two examples also satisfy the annulus condition for maps. Lift a
$\pi_1$-injective cylinder equivariantly to the convex chamber. Its
generator preserves the two walls containing the lifts of its
boundary curves. If the walls coincide, nearest-point projection
and straight homotopy deform the cylinder into that wall. Positive
distance between the walls would force the generator to fix the
midpoint of their common perpendicular. In the remaining case the
generator translates along a cusp strip. Homotope equivariantly to a
horizontal strip high in the cusp with the same period. Convexity
keeps the homotopy in the chamber and each boundary line in its wall.
Retract the cusp to the truncating annulus. If the two boundary
curves start on parabolic sections, the unique fixed point of the
generator puts them in the same lifted cusp, and the same construction
applies.

\head{The metric hypothesis.}
Consider the product of a compact pair of pants $F$ with an interval
$I$, marked along $\partial F\times I$. Its horizontal double is
$F\times S^1$, whose fundamental group has nontrivial center. Thus
the product cannot carry the required finite-volume metric. Yet
the rims of every embedded incompressible annulus on the horizontal
surfaces follow a single cuff by homology. The solid-torus argument
in the proof of Corollary~\ref{sutcor} applies since that cuff is
primitive in $H_1(F)$. The cylinder traced by a
nonperipheral loop from bottom to top cannot be deformed into a
suture or a single side while keeping its ends on their respective
horizontal sides.

\head{Disconnected competitors.}
A component with nonempty horizontal boundary has volume at least
$\VM$. Any additional component with empty horizontal boundary and
a torus end has volume at least $\sqrt3/4$. To see this, expand
a single cusp to first tangency and normalize its height to one.
The tangent unit balls and their translates force every nonzero
lattice vector to have length at least one, so the cusp area is at
least $\sqrt3/2$. For a closed component Przeworski
\cite[Corollary~4.11]{Przeworski} gives the lower bound $0.276666$.
Each contribution exceeds $5.55-\VM$.

\Needspace{11\baselineskip}
\subsection{The minimum for three cusps}\label{sec:minproof}
\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:minimum}]
We apply Zhang's reduction \cite[Theorem~1.5]{Zhang}. We give the volume comparison explicitly to clarify why the nonempty boundary case of Conjecture~1.4 suffices.

Let $M$ be as in Theorem~\ref{thm:minimum} and let $\overline M$ be its compact truncation. A class is \emph{libroid} if its sutured guts consist only of solid tori and copies of $T^2\times I$ \cite[Definition~4.11]{Zhang}. If every class in $H_2(\overline M,\partial\overline M;\Z)$ is libroid, then \cite[Theorem~1.3]{Zhang} gives
\[
     \Vol M\ge \tfrac32 v_{\rm oct}=5.4957\ldots>\VM ,
\]
where $v_{\rm oct}$ denotes the volume of a regular ideal octahedron.

Otherwise we can choose a primitive nonlibroid class, since parallel copies of a libroid representative add only product regions. Take a facet surface $F$ for this class, that is, the union of a maximal family of disjoint, nonparallel, properly norm-minimizing representatives \cite[Definition~3.1]{AZ}. Cut $\overline M$ along $F$ to obtain $X$. By the classification in \cite[Proposition~3.2 and its proof]{Zhang}, the sutured guts of $X$ contain an acylindrical taut component $Q$ of the hyperbolic pared type. Thus $Q$ has the finite-volume metric with geodesic horizontal boundary described in \cite[\S2]{Zhang}. Each component of $X$ meets a copy of $F$. Cutting further along product disks and product annuli leaves horizontal faces on each resulting piece, since each cut has boundary arcs or circles on the horizontal faces. In particular the horizontal boundary of $Q$ is nonempty.

\head{Why the volume of $Q$ is counted.}
Double $X$ along the two copies of $F$, obtaining $W$ with toral boundary. Write $\|W,\partial W\|$ for relative simplicial volume and $v_{\rm tet}$ for the volume of a regular ideal tetrahedron. Since $F$ is incompressible, the first inequality of \cite[Theorem~2.3]{Zhang}, in the form of \cite[Theorem~9.1]{AST}, gives
\[
  \Vol M\ge\Vol\bigl(\operatorname{Guts}(M,F)\bigr)
       =\tfrac12 v_{\rm tet}\|W,\partial W\|.
\]
Here $\operatorname{Guts}(M,F)$ denotes the pared guts \cite[\S2]{Zhang}. We must relate this quantity to the sutured component $Q$.
The product disks and product annuli defining the sutured guts \cite[Definitions~2.14--2.17]{AZ} double to annuli and tori in $W$. These doubled surfaces are $\pi_1$-injective. Indeed, collapse the two copies of each component of $X$ to vertices, using collars of the horizontal faces as edges. A doubled arc running from a positive to a negative face crosses two distinct edges and has infinite order in this graph. This proves injectivity for a doubled disk. For a doubled annulus the other generator, its core, maps trivially to the graph but has infinite order in $X$. Otherwise both rims would bound disks on the incompressible faces, and irreducibility would give the excluded solid cylinder. Folding $W$ back onto $X$ preserves this infinite order.

Cutting $W$ along these surfaces produces the horizontal doubles of the pieces. Indeed, the two copies of each cut disk or annulus form part of the new vertical boundary after rounding corners. The pieces inject on fundamental groups by the normal form theorem. In particular the hyperbolic double of $Q$, truncated at its cusps, has incompressible boundary tori in $W$. Push these tori slightly into that double. Additivity along incompressible tori \cite[Theorem~1.3]{Additivity} and hyperbolic proportionality give
\[
          v_{\rm tet}\|W,\partial W\|\ge 2\Vol Q .
\]
Combining the two inequalities with Corollary~\ref{sutcor} gives
\begin{equation}\label{eq:sharpchain}
   \Vol M\ge \tfrac12 v_{\rm tet}\|W,\partial W\|\ge\Vol Q\ge\VM .
\end{equation}
The magic manifold has exactly three cusps and realizes the bound.
\end{proof}

\subsection{Equality in the cutting inequality}\label{sec:equality}
If $\Vol M=\VM$, equality holds throughout \eqref{eq:sharpchain} and $Q$ is one of the two cuts. For either cut the Euler characteristic bound in \cite[Theorem~2.3]{Zhang} gives only $v_{\rm oct}$. What matters here is equality in the first inequality of that theorem. Since the cut along $F$ may also contain product regions, we need to recover a totally geodesic surface in $M$ itself. We use the compact doubling argument of Agol, Storm and Thurston \cite[\S\S8--9]{AST}, keeping track of a local variation at equality. Compare \cite[Theorem~5.5]{CFW} for gluing acylindrical pieces.

\begin{lemma}\label{lem:sharp}
With $F$ and $W$ as in Section~\ref{sec:minproof}, suppose that
$\Vol M=\tfrac12 v_{\rm tet}\|W,\partial W\|$.
Then $M$ contains a connected, properly embedded, two-sided, nonseparating totally geodesic surface of finite area.
\end{lemma}
\begin{proof}
\head{The two doubles.}
Each component of $F$ is incompressible and represents a nonzero relative class. Indeed each summand of a norm-minimizing representative minimizes norm, and the norm is nondegenerate here. Thus each component has negative Euler characteristic. On each cusp torus the boundary circles are essential and coherently oriented, since the representatives are properly norm-minimizing and represent the same class \cite[Definitions~2.4, 2.19 and~3.1]{AZ}.

Double $\overline M$ along its tori to obtain $Z$ and double $F$ there to obtain $S$. A closed component of $F$ gives two copies. Each component of $S$ is nonseparating, as witnessed by a loop in one half intersecting it algebraically once. Each is also incompressible. To see this, an arc in a component of $F$ homotopic rel endpoints into a boundary torus must be peripheral in the surface. Indeed, transport the boundary loops at its ends along the arc. They agree up to inversion in $\pi_1\overline M$, since they have the same primitive slope, and hence in the surface group. Distinct cuffs are not freely homotopic there, and a cuff subgroup is its own normalizer. The normal form theorem for the splitting along the tori now takes a reduced loop of the doubled surface to a reduced loop in $Z$.

Write $\mathcal D$ for doubling along the entire boundary. Cutting $Z$ along $S$ and doubling the result gives $\mathcal D W$, since the two gluings of four copies of $X$ commute. By additivity along the tori, $\|\mathcal D W\|=2\|W,\partial W\|$. Indeed the gluing identifies the two copies of each peripheral kernel \cite[Theorem~1.3]{Additivity}. Retain one component of $S$ per parallel class, calling the resulting surface $S_0$. Omitting a parallel copy of a component $S_i$ removes a product region whose double $S_i\times S^1$ has simplicial volume zero. It only adds a collar to the adjacent piece. Thus, for $Y$ obtained by cutting $Z$ along $S_0$,
\begin{equation}\label{eq:doublecut}
 \tfrac12 v_{\rm tet}\|\mathcal D Y\|
   = v_{\rm tet}\|W,\partial W\|=2\Vol M .
\end{equation}

\head{A scalar curvature estimate.}
For a compact three-manifold with metric $g$ of negative scalar curvature $R_g$ put
\[
  \mathcal E(g)=\int(-R_g/6)^{3/2}\,dV_g .
\]
For every such metric on $Y$ with minimal boundary we have
\begin{equation}\label{eq:energy}
       \mathcal E(g)\ge \tfrac12 v_{\rm tet}\|\mathcal D Y\|.
\end{equation}
Indeed, with $\Delta=\operatorname{div}\nabla$, solve
\[
 -8\Delta u+R_g u+6u^5=0,\qquad \partial_\nu u=0,\qquad u>0 .
\]
Small and large positive constants are lower and upper solutions. Starting at the lower one, iterate the inverse of $-8\Delta+K$ with Neumann data on $(K-R_g)u-6u^5$, choosing $K>0$ so this expression increases on the given interval. The maximum principle bounds the increasing iterates between the constants, and elliptic $W^{2,p}$ estimates for $p>3$ and bootstrapping give a smooth solution. The metric $u^4g$ has scalar curvature $-6$ and minimal boundary. Testing the equation against $u$ and using H\"older gives
\[
 6\int u^6\,dV_g\le \int(-R_g)u^2\,dV_g
 \le 6\mathcal E(g)^{2/3}\left(\int u^6\,dV_g\right)^{1/3}.
\]
Thus the volume of $u^4g$ is at most $\mathcal E(g)$. The compact minimal-boundary inequality \cite[Theorem~7.1]{AST} proves \eqref{eq:energy}.

\head{Approximating the cusp metric.}
Write each cusp as $dt^2+e^{-2t}g_{\rm flat}$ for $t\ge0$, where $g_{\rm flat}$ is a flat torus metric. For $T>2$ truncate at $T$ and replace $e^{-t}$ by
\[
 f_T(t)=e^{-t}+\eta(t)e^{t-2T},
\]
where $0\le\eta\le1$ is smooth, zero near $0$ and one for $t\ge1$. Near $T$ this is $2e^{-T}\cosh(T-t)$, so doubling gives a smooth metric $G_T$ on $Z$. The scalar curvature on the ends is $-4f_T''/f_T-2(f_T'/f_T)^2$, bounded and strictly negative for large $T$. On compact subsets of either half the metrics converge smoothly to the original hyperbolic metric. Since $f_T\le2e^{-t}$, dominated convergence gives
\[
                  \mathcal E(G_T)\longrightarrow 2\Vol M.
\]

For $G_T$ choose least area representatives of the component homotopy classes of $S_0$. The manifold $Z$ is irreducible by incompressibility of the gluing tori and aspherical since the pieces and the gluing tori are aspherical. By Freedman, Hass and Scott \cite[Theorems~1.1, 5.1 and~6.2]{FHS} the representatives form a disjoint collection $\Sigma_T$ of embedded stable minimal surfaces. The double-cover alternative would make the original component separating. Coincident images would make two components parallel by Waldhausen's isotopy theorem \cite[\S5]{Wald}. The areas are uniformly bounded by comparison with fixed representatives extended along the cusps as vertical annuli and doubled, since $\int_0^T f_T(t)\,dt\le2$.

We explain why the isotopies can be made simultaneously. Having aligned some components, lift a homotopy for the next one to the universal cover. Its surface subgroup fixes the two vertices containing the initial and final lifts in the tree dual to the aligned surfaces. If these vertices differ, the subgroup lies in an edge stabilizer. It has finite index there, since an infinite-sheeted cover of a closed surface has zero second homology. Thus the original surface is homotopic in the aspherical manifold $Z$ to a finite cover of an aligned surface followed by inclusion. Its nonseparating class is primitive, so the degree is one, contradicting the choice of $S_0$. The two lifts therefore lie in one vertex space. This space is contractible, being the universal cover of an irreducible piece with incompressible boundary. Hence the maps are homotopic there equivariantly. Apply \cite[Corollary~5.5]{Wald} in the cut manifold and continue.

Cutting along $\Sigma_T$ now gives a metric $g_T$ on $Y$ with minimal boundary. By \eqref{eq:doublecut} and \eqref{eq:energy},
\begin{equation}\label{eq:squeeze}
        2\Vol M\le\mathcal E(g_T)=\mathcal E(G_T)\longrightarrow 2\Vol M .
\end{equation}

\head{A surface survives in $M$.}
In the first half, pass to a subsequence converging smoothly on compact subsets as sheets, allowing multiplicity. Indeed Schoen's stable curvature estimate \cite[Theorem~5.6]{CFW} gives uniform curvature bounds on every fixed compact set. In sufficiently small balls we thus have graphical disks of uniform radius over their tangent planes. Each disk meeting a smaller ball costs a definite area, so the number of sheets is locally bounded. Interior estimates for the minimal graph equation and a diagonal argument give the convergence. Embeddedness rules out transverse crossings of the limit disks, and the maximum principle identifies disks that touch. The support is a closed embedded surface, possibly disconnected, with complete properly embedded components of finite area.

Choose the parallel-class representatives so that one marked component meets the first half. Fix a loop there with algebraic intersection one with that component. A closed two-form dual to the loop, supported in a compact tubular neighborhood, integrates to one on the corresponding oriented minimal representative for every large $T$. In the limit the marked sheets give locally constant signed multiplicities on oriented disks. These counts stabilize after taking a subsequence, and the integrals converge on the compact support. A one-sided component has signed multiplicity zero, since continuation around an orientation-reversing loop negates the count. Some two-sided component therefore has nonzero intersection with the loop and is nonseparating.

\head{The first variation at an outer sheet.}
Suppose a limit disk has second fundamental form nonzero at a point. Choose a small cylinder in which the support is a single disk. The top sheet among all nearby sheets has a collar of fixed positive width on its upper side over a smaller disk, by the ordering of the graphs and smooth convergence. This gives boundary collars in the cut manifolds converging smoothly to a hyperbolic collar with minimal boundary.

In the limit collar use outward signed distance $r\le0$, so that $g=dr^2+g_r$ and $A=\tfrac12\partial_r g_r|_{r=0}$ is the second fundamental form. Choose $\phi\ge0$ supported inside the disk with $\int\phi |A|^2\,dA>0$. Extend $L_0=-\phi g_0^{-1}A$ by parallel transport along the normals and cut it off in $r$. Each $L_r$ is self-adjoint and trace-free. Set
\[
          g(\epsilon)=dr^2+g_r\big(\exp(\epsilon L_r)\,\cdot,\cdot\big).
\]
The area density of each slice is fixed, so its logarithmic normal derivative, the mean curvature, is unchanged. Scalar curvature stays negative for small $\epsilon$.

Put $h=g'(0)$. The scalar curvature variation on the support is
\[
 R'(0)=-\langle\operatorname{Ric},h\rangle
       +\operatorname{div}\operatorname{div}h-\Delta\operatorname{tr}h
       =\operatorname{div}\operatorname{div}h,
\]
since the metric is hyperbolic and $h$ is trace-free. As $h(\nu,\cdot)=0$ throughout the collar, a tangential orthonormal frame gives $(\operatorname{div}h)(\nu)=-\langle A,h\rangle$ at the boundary. At $R=-6$ the derivative of $(-R/6)^{3/2}$ is $-1/4$. The change of the integral over the collar thus satisfies
\[
 \left.\frac{d}{d\epsilon}\right|_0 \mathcal E(g(\epsilon))
    =\frac14\int\langle A,h\rangle\,dA
    =-\frac14\int\phi |A|^2\,dA<0 .
\]
Fix a small positive $\epsilon$ giving strict decrease. On the approximating collars use the same construction with their own second fundamental forms. The changes in the integral converge to the negative change just obtained, while the rest of each metric stays fixed. This contradicts \eqref{eq:energy} and \eqref{eq:squeeze}. The limit is therefore totally geodesic, proving the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:minimum}]
Suppose $\Vol M=\VM$. The all-libroid bound is strict, so equality holds throughout \eqref{eq:sharpchain}. Let $P$ be the totally geodesic surface given by Lemma~\ref{lem:sharp}. Cutting along $P$ produces a connected hyperbolic manifold $N$ of the same volume with two boundary copies of $P$. Each puncture of $P$ gives an annular cusp. Indeed the ends of a finite-area geodesic surface are cusps, and sufficiently high in an ambient cusp their lifts are vertical planes.

The estimate \eqref{eq:half} used no condition on the incidence of annular cusps. With $n=-2\chi(P)$ it gives $\Vol N\ge-\pi\chi(P)\log3$. Hence $\chi(P)=-1$. If $P$ is a once-punctured torus, its single cusp opens into an annulus joining the two copies. Theorem~\ref{thm:boundary} would then force both copies to be pairs of pants.

Thus $P$ is a pair of pants. If two ends were on the same cusp of $M$, then $N$ would have three annular cusps and at least one torus cusp. Since $\chi(\partial N)=-2$, Yoshida \cite[Lemma~3.2 and Theorem~4.1]{Yos4} would give $\Vol N\ge2v_{\rm oct}$, a contradiction. Each cusp therefore receives exactly one end. Theorem~\ref{thm:boundary} identifies $N$ with $D$ or $C$, and Corollary~\ref{glue} gives $M\cong\Mg$ in either case.
\end{proof}

\section{Forcing a pair of pants}\label{sec:reduction}
We turn to Theorem~\ref{thm:cusps}. The estimate $\tfrac32 v_{\rm oct}$ in the all-libroid case is less than $5.55$, so the preceding argument leaves open the classification in this range. We will find a totally geodesic pair of pants whose complement can be recognized by Theorem~\ref{thm:boundary}.

Let $M$ satisfy the hypotheses of Theorem~\ref{thm:cusps}. Mark three of its cusps. When we enlarge a horocusp \emph{individually}, we disregard the other cusps.

\begin{prop}\label{pants}
Suppose that $\Vol M\le 5.55$ and that each of three marked cusps individually admits an embedded open horocusp of volume at least $2.62$. Then $M$ contains a properly embedded totally geodesic pair of pants with one end on each of the three marked cusps.
\end{prop}

\subsection{Reduction to three large cusps}
By Gabai, Haraway, Meyerhoff, Thurston and Yarmola \cite[Theorem~1.1, Table~1 and Remarks~1.1(i)]{GHMTY}, either every cusp admits such a horocusp or $M$ is a Dehn filling of one of sixteen listed manifolds. Filling a cusp caps its boundary torus in a compact truncation. The surviving tori have disjoint product ends with compact complement and account for every end. Only $\texttt{s776}=\Mg$ has three cusps among the sixteen manifolds, so in this case the filling is empty. Mostow--Prasad rigidity gives the required isometry. This is the only use of the computer-assisted low cusp volume theorem.

It remains to handle the case of three individually large cusps. We prove Proposition~\ref{pants} in this section and the next three, then apply the boundary classification in Section~\ref{sec:meridians}.

\subsection{Two triangles with the same sides}\label{two}
Assume the hypotheses of Proposition~\ref{pants} and let $\Gamma$ be the deck group of $M$. A lift of a cusp means its parabolic fixed point. The stabilizer acts on a horosphere there by translations, so a deck map fixing two distinct lifts is the identity. An edge is a $\Gamma$-orbit of a pair of lifts. A triangle is an orbit of triples, one lift at each of the three marked cusps. Its sides are the three edge orbits. Centers of horoballs refer to their ideal centers.

\begin{lemma}\label{repeat}
Take one $\Gamma$-orbit of closed horoballs at each of the three marked cusps, with pairwise disjoint interiors. Suppose two different triangles have the same three sides. If two sides join tangent balls, then a properly embedded totally geodesic pair of pants meets all three marked cusps.
\end{lemma}
\begin{proof}
Align one tangent side of the two triples and normalize the first triple to $\infty,0,1$, with the two tangent sides incident to $\infty$. The infinite ball begins at height $h$, and the finite balls have diameter $h$.

The aligned edge is $(\infty,0)$. The labels force the side maps to match endpoints individually. Since the other side orbits agree, the remaining vertex of the second triangle is the image of $1$ by a translation $U(z)=z+u$ fixing $\infty$ and by a parabolic $V(z)=z/(vz+1)$ fixing $0$. Both belong to $\Gamma$. Thus $1+u=1/(1+v)$ and $uv\ne0$. Now $V^{-1}U$ fixes $1$ and has trace $2-uv$ in the indicated determinant-one lifts. This is $\pm2$, giving $uv=4$ and $u+v=-4$. Consequently $u=v=-2$.

In the vertical plane $P$ over $\R$, these parabolics generate the orientation-preserving subgroup $H$ of the reflection group of the ideal triangle $(\infty,0,1)$. Indeed, they are products of the adjacent reflections up to inversion. The reflected triangles tile $P$. Their double $P/H$ is a pair of pants. Call the $H$-translates of the three vertex balls principal. They include diameter-$h$ balls at all integers, with alternating labels. The images of the infinite ball by $V^{\pm1}$ and translations by two give balls of diameter $1/(4h)$ at every half-integer. They carry the label of $\infty$.

\head{Only principal balls meet $P$.} Use $H$ to move a point of intersection into one of the triangles $(\infty,0,\pm1)$. In the second, reflect the whole picture in $x=0$ for the calculation. The three vertex balls then have exactly the stated sizes. Write the point as $(x,t)$, with $0\le x\le1$ and $x(1-x)\le t^2$. An additional ball over $z\in\C$ of diameter $D$ would satisfy $t\le D\le h$. By disjointness from the finite vertex balls,
\[
 Dh\ \le\ (1-x)|z|^2+x|z-1|^2
     =|z-x|^2+x(1-x)\ \le\ |z-x|^2+t^2\ \le\ Dt .
\]
Thus $t=D=h$, $z=x$ and $x(1-x)=t^2>0$. But disjointness from the principal ball at $1/2$ gives $|x-1/2|^2\ge D/(4h)=1/4$, impossible for $0<x<1$.

Two translates of $P$ sharing a principal ball are equal or disjoint. Indeed each label gives a single $H$-orbit of principal balls. Thus after composition with an element of $H$ the matching transformation fixes that ball. In its cusp chart a translation sends a vertical plane to a parallel or identical plane. If distinct translates cross, their intersection line must therefore avoid all closed principal balls. But each triangle has two sides covered by its vertex balls. The line cannot run into a vertex, even along an edge. To pass through a triangle it would therefore have to enter and leave through the one remaining side, which is impossible.

Finally, an element preserving $P$ takes the infinite ball to a principal ball of the same label, so we may adjust by $H$ to fix the infinite ball. It acts by a real translation. The image of the ball at $0$ has diameter $h$ and a different label from every half-integer ball. Its center stays at least $1/2$ from every half-integer, so is an integer, necessarily even by its label. Thus the stabilizer is exactly $H$. The induced immersion is injective. Its three ends exit the cusps, giving properness and hence an embedding.
\end{proof}

\section{Six weights and a volume inequality}\label{weights}
For the proof of Proposition~\ref{pants} suppose that the required pair of pants does not exist. Set $S=5.24$ and $\beta=.866<\sqrt3/2$.
Terminating decimals in inequalities are exact. Choose equivariant horoballs with quotient boundary area one at each marked cusp. Allow overlaps for now. For distinct lifts let the weight be the exponential of the signed distance between their horoballs along the joining line. With the first ball at infinity above height one a finite ball of weight $w$ has diameter $1/w$. Two finite balls over $z,z'$ with diameters $D,D'$ have mutual weight
\begin{equation}\label{centers}
                             \frac{|z-z'|^2}{DD'} .
\end{equation}
These formulas follow by inversion. Rescaling the endpoint areas to $A_i,A_j$ divides the weight by $\sqrt{A_iA_j}$, also when $i=j$. We always quote weights at area one unless otherwise specified.

\subsection{Ordered edges} For labels $i\ne j$, fix an $i$-lift at infinity. The $ij$ edges correspond to orbits of $j$-centers under the lattice there. They form an infinite list. Indeed, successive powers of a parabolic at a third label move a $j$-center through distinct points converging to a finite point. Eventually these lie in a disk projecting injectively to the torus.

Write $w_1\le w_2\le\cdots$ for this list with ties allowed. To see local finiteness, observe that each weight between distinct lifts of one label is at least $S$. Indeed, area is twice cusp volume, and expanding that cusp alone to area $S$ divides its self-weights by $S$. By \eqref{centers} all $j$-centers with weight at most $w$ are separated by at least $\sqrt S/w$, including translates of one center. The planar packing theorem of Thue \cite{Thue} gives area per center at least $\beta S/w^2$. In particular
\begin{equation}\label{ordered}
 w_n^2\ge n\beta S,\quad
 w_1>2.13,\quad w_2>3.012,\quad w_3>3.689,\quad w_4>4.26,\quad w_5>4.65 .
\end{equation}

\subsection{Simultaneous tangencies}
By the horoball density bound of B\"or\"oczky, the total area of a disjoint decoration is at most $\sqrt3\,\Vol M/v_{\rm tet}<9.49$, where $v_{\rm tet}>1.014$ is the volume of a regular ideal tetrahedron. See Adams \cite[page~277]{Density}. For each pair of labels choose one orbit of least weight and call the corresponding edge \emph{selected}. For these three weights $w_{ij}$ put
\[
             A_i=\frac{w_{ij}w_{ik}}{w_{jk}},\qquad \{i,j,k\}=\{1,2,3\}.
\]
Thus $w_{ij}^2=A_iA_j$. Relabel so that $a=A_1\le b=A_2\le c=A_3$. Capping all three areas at $S$ gives a packing by the rescaling rule. If $c\ge S$, it has total area at least $2S$ when $b\ge S$, and at least $S+2\sqrt{ab}>S+4.26$ otherwise. Both exceed $9.49$. Thus the original areas already give a packing, with a tangency at each selected edge.

In particular two selected edges and any fixed third edge occur together in at most one triangle orbit, by Lemma~\ref{repeat}. The first and second weights at area one will be denoted by
\[
 \begin{array}{c@{\qquad}ccc}
 \toprule
 \text{pair}&ab&ac&bc\\\midrule
 \text{first}&x=\sqrt{ab}&y=\sqrt{ac}&z=\sqrt{bc}\\
 \text{second}&X&Y&Z\\\bottomrule
 \end{array}
\]
Here $ab,ac,bc$ in the top row indicate pairs of labels. The arithmetic--geometric mean inequality gives
\[
    x+y+z\le a+b+c\le9.49,\qquad
    x\le3.17,\quad y\le3.36,\quad z\le4.75 .
\]
For $y$ use $8ac\le(2a+c)^2\le9.49^2$.

\subsection{Truncated Voronoi regions}
Return to the three area-one neighborhoods, which form a packing by \eqref{ordered}. Compare signed distances to all their lifts. A nearest lift exists by local finiteness. Ties lie on a countable union of null bisectors. Indeed balls within bounded distance of a compact set contain disjoint unit hyperbolic balls within a larger compact set. Take the region for an infinite lift at height one and a fundamental parallelogram $F_0$ for its lattice. At $(z,t)$ the distance to this lift is $-\log t$ and that to a finite ball over $z_0$ of diameter $D$ is
\[
                \log\big((|z-z_0|^2+t^2)/(Dt)\big).
\]
Put $v=t^{-2}$. Twice hyperbolic volume becomes $d^2z\, |dv|$. At height parameter $v$, the disk $|z-z_0|^2<D-1/v$ is lost from the infinite region. For $0<v\le W$ bound the area lost by the sum of the disk areas, counting overlaps. Unfold each center orbit across all translates of $F_0$. With $[s]_+=\max(s,0)$ the cost of one orbit is
\[
 \int_0^W\pi\pos{D-1/v}\,dv=\Phi(WD),\qquad
 \Phi(s)=\begin{cases}\pi(s-1-\log s)&s>1,\\ 0&0<s\le1.\end{cases}
\]
This is Wang's cutoff estimate \cite[Lemma~4.1]{Wang}. Set $W=4.65$ and $F(u)=\Phi(W/u)$. A self-edge has weight at least $S>W$. By \eqref{ordered} only the first four weights of each distinct pair can contribute, once at each end. Summing over the three cells, dividing by two and using that $F$ is nonincreasing gives
\begin{align}
  1.425&\le6.975-\Vol M\le B(x,X)+B(y,Y)+B(z,Z),\label{fee}\\
 B(u,U)&=F(u)+F(U)+F(\max(U,3.689))+F(\max(U,4.26)).\notag
\end{align}
The contradiction will come from showing that the tori cannot simultaneously have the low weights required by \eqref{fee}.

\section{Two projections of one displacement}\label{row}
\subsection{Separation on a flat torus}
On a unit-area flat torus take a reduced basis with squared lengths $h\le k$ and inner product $s$, so $hk=1+s^2$, $0\le s\le h/2$ and $h\le2/\sqrt3<1.155$. Make either vector horizontal, say the one of squared length $t$, then multiply lengths by $\sqrt t$. The horizontal period is $t$ and the rows are one apart.

Suppose the original squared separation of two points is at least $d$ for every relative translate and at least $D\ge d$ with at most one exception. Define
\[
  E(t,d,D)=\rt{td-\tfrac14\pos{t+d-D}^2},\qquad
  L(t,d)=\rt{td-t^2/4}.
\]
The circular distance of the heights modulo one is at least $E(t,d,D)$. In each row distinct translates give the two closest offsets $x,t-x$ in absolute value, $0\le x\le t/2$. The farther meets the stronger bound even at a tie, since otherwise both would fail it. The minimum of $\max(td-x^2,tD-(t-x)^2)$ is at $x=\pos{t+d-D}/2$. For $D\ge t+d$ this point is $0$, where the first term still gives a lower bound. Taking the nonnegative square root of the positive part proves the assertion. Of two successive rows bracketing a height at least one has no exception. Therefore
\begin{equation}\label{proj}
                       E(t,d,D)+L(t,D)\le1 .
\end{equation}
There is a useful second estimate. The basis triangle in the $h$-scale has vertices $(0,0),(h,0),(s,1)$ and circumcenter $(h/2,(1-s(h-s))/2)$. The triangles tile the plane and every point in one lies within the circumradius of some vertex, by barycentrically averaging the squared distances. Thus
\begin{equation}\label{circum}
                        4hd-h^2\le (1-s(h-s))^2 .
\end{equation}

\subsection{The three points}
We use the following three orders for the selected and second weights.
\[
 (u,v,w,U,W)=(x,y,z,X,Z),\quad(y,x,z,Y,Z),\quad(z,x,y,Z,Y).
\]
Here $u$ and $v$ are selected incident weights, $w$ is opposite, and $U,W$ are the next weights over $u,w$. The common cusp has area $uv/w$ in the tangent decoration. The first two orderings use the torus of area $a$ and the third uses that of area $b$. For the projections we rescale each torus to area one.

Choose a reduced lattice basis. Its squared lengths $h,k$ and inner product $s$ satisfy
\[
   S/\min(u,v)^2\le h\le k,\quad h\le1.155,\quad 0\le s\le h/2,\quad hk=1+s^2 .
\]
The lower bound on $h$ follows by comparing translates of either selected center. Let $J,J'$ be the centers for the weights $u,U$ and let $K$ be the selected center for $v$. Put
\[
 d=\frac{w}{uv},\quad D=\frac{W}{uv},\quad e=\frac S{uU},
 \qquad f=\frac{w}{vU},\quad F_*=\frac{W}{vU}.
\]
The squared separations in Figure~\ref{fig:rows} follow from \eqref{centers}. In the first and third rows there is at most one exception to the stronger bound. Indeed, hold $J$ or $J'$ fixed and vary the translate of $K$. Two exceptions would use the same selected opposite edge of weight $w$. The resulting triangles would be distinct because the stabilizer of the fixed incident edge is trivial. Their sides agree, and the sides of weights $v,w$ are tangent in the selected decoration, contrary to Lemma~\ref{repeat}.

\begin{figure}[htbp]
\centering
\begin{minipage}{.45\linewidth}
\centering
\begin{tikzpicture}[scale=.79,line cap=round,>=Stealth,every node/.style={font=\small}]
\foreach \y in {0,2.25} \draw[teal!65] (-.65,\y)--(4.55,\y);
\draw[dashed,gray] (0,0)--(.55,2.25) (3.2,0)--(3.75,2.25);
\draw[ink,thick,-{Stealth}] (0,0)--(1.46,.805)--(-.03,1.62)--(.55,2.25);
\draw[dotted] (-.65,.805)--(4.55,.805) (-.65,1.62)--(4.55,1.62);
\foreach \x/\y in {0/0,3.2/0,.55/2.25,3.75/2.25} \fill[teal] (\x,\y) circle(2.6pt);
\fill[rust] (1.46,.805) circle(2.7pt);
\foreach \x in {-.03,3.17} \draw[teal,line width=1.05pt,fill=white] (\x,1.62) circle(2.6pt);
\node[below] at (0,-.05) {$J$};
\node[above right] at (1.46,.805) {$K$};
\node[above left] at (-.03,1.62) {$J'$};
\draw[<->] (4.25,.805)--node[right]{$\xi_h$}(4.25,1.62);
\node[below] at (3.2,-.05) {$J+(h,0)$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.54\linewidth}\centering
\renewcommand{\arraystretch}{1.35}
$\begin{array}{c@{\qquad}cc}
 \toprule
 &\text{all translates}&\text{except at most one}\\
 \midrule
 J,K & d & D\\
 J,J'& e & e\\
 J',K & f & F_*\\
 \bottomrule
\end{array}$
\end{minipage}
\caption{The three centers seen along a reduced basis vector and the lower bounds on their squared separations. The coordinates $\xi_h$ and $\xi_k$ come from the same pair $J',K$.}\label{fig:rows}
\end{figure}

Applying \eqref{proj} to $J,K$ gives
\begin{equation}\label{pair} E(h,d,D)+L(h,D)\le1 .\end{equation}
For $J',K$ let $\xi_h,\xi_k$ denote the two circular separations, indexed by the chosen basis vector even when $h=k$. In either projection the sum of the three circular distances is at most one. Thus
\begin{equation}\label{triple}
     E(t,f,F_*)\le\xi_t\le\min\{1/2,1-E(t,d,D)-L(t,e)\}.
\end{equation}
Apply \eqref{circum} to $J,J'$. Also round the two coefficients of the vector from $J'$ to $K$ in the lattice basis to the nearest integers. The absolute residues are $\xi_k,\xi_h$ respectively, since projection along either basis vector reads the coefficient of the other. The squared norm of this representative is at least $f$. Consequently
\begin{equation}\label{gram}
  4he-h^2\le(1-s(h-s))^2,\qquad
  f\le k\xi_h^2+h\xi_k^2+2s\xi_h\xi_k .
\end{equation}
In particular the two projections refer to the same displacement vector.

\section{Excluding the six weights}\label{improve}
We prove that no six weights can satisfy the bounds in Sections~\ref{weights} and~\ref{row}. The calculation subdivides only the three \emph{first} weights. Every improvement of a second weight at one cusp becomes a stronger separation bound at another. We first give the geometric test for such an improvement.

A box consists of intervals for $x,y,z$ and lower bounds for $X,Y,Z$. We seek to raise one of the latter to $U_0\le5.6$. Assume $U\le U_0$. Use upper endpoints for $u,v,U$ and lower endpoints for $w,W$. This can only lower $d,D,e,f,F_*$. We maintain $W\ge w$ for the lower endpoints. The weakened bounds preserve all the necessary inequalities. Indeed $L(t,d)$ is nondecreasing in $d$, and $E(t,d,D)$ is nondecreasing in each of $d,D$ on $d\le D$, since $\pos{t+d-D}\le t$. The left sides of \eqref{gram} can only decrease. Geometrically, one may keep the original exceptional translate.

\head{Only endpoints are needed.} Take $p\le h\le q$ in the allowed range. For any of the three pairs put
\[
 J_{p,q}(d,D)=
    \min_{t=p,q}\rt{td-\tfrac14(t+d-D)^2}.
\]
The radicand is concave in $t$. Thus $J_{p,q}(d,D)$ is a lower bound for $E(t,d,D)$ throughout this interval. Dropping the inner positive part only decreases the bound. Write
\[
 A=J_{p,q}(d,D),\quad B=J_{p,q}(e,e),\quad C=J_{p,q}(f,F_*).
\]
If $A+B+C>1$, equation~\eqref{triple} is impossible. Otherwise
$\xi_h\le m=\min(1/2,1-A-B)$.

\head{Improving the shear.} Start with $T=q/2$ as an upper bound for $s$. If $p\ge.325$ and
\[
                    2B+.325(p-.325)>1,
\]
use $T=.325$ instead. Indeed $0\le s\le h/2$ gives $0<1-s(h-s)$, and \eqref{gram} implies $2B\le1-s(h-s)$. If $s\ge.325$, the function $r(h-r)$ is increasing up to $h/2$ and we have a contradiction.

\head{Reading the other coordinate.} Now
\[
 P=1/q\le k\le (1+T^2)/p=Q,\quad
 \xi_k\le n=\min\{1/2,\pos{1-J_{P,Q}(d,D)-J_{P,Q}(e,e)}\}.
\]
The Gram inequality excludes this interval if
\[
                        Qm^2+qn^2+2Tmn<f.
\]
The test starts at $[S/\min(u,v)^2,1.155]$ and permits at most four levels of bisection in $h$. If every subinterval is excluded, then $U>U_0$. Notice that no box for $k$, $s$, or either coordinate is carried through the tree. Only the improved lower bound for a second weight is retained after this local test.

\begin{lemma}[Finite exclusion]\label{lem:finite}
Let $x\le y\le z$ and $X\ge x$, $Y\ge y$, $Z\ge z$ satisfy \eqref{ordered} and the area bounds of Section~\ref{weights}. Suppose that for each of the three orderings in Section~\ref{row} there exist $h,k,s,\xi_h,\xi_k$ satisfying
\[
 \frac{S}{\min(u,v)^2}\le h\le k,\quad h\le1.155,\quad
 0\le s\le h/2,\quad hk=1+s^2,\quad
 0\le\xi_h,\xi_k\le\tfrac12
\]
and \eqref{pair}, \eqref{triple} and \eqref{gram}, with \eqref{triple} imposed in both projections. Then \eqref{fee} is impossible.
\end{lemma}
\begin{proof}
Start with the box
\[
 [2.13,3.17]\times[2.13,3.36]\times[2.13,4.75],\qquad X,Y,Z\ge3.012 .
\]
Bisect a longest interval and retain the ordering $x\le y\le z$ in both children. Before each split, raise lower bounds using the test above. Discard a box if the lower sum exceeds $9.49$, if \eqref{pair} fails, or if the upper bound in \eqref{fee} is below $1.425$. Every feasible triple survives at least one branch of every split, since both children include the dividing point. The exact algorithm of Appendix~\ref{proof} terminates with $567$ discarded boxes and none left.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pants}]
If the desired surface did not exist, Lemma~\ref{repeat} would give the exceptional-translate restriction for each of the three orderings. The weights of the actual cusp lifts would then satisfy all the inequalities excluded by Lemma~\ref{lem:finite}.
\end{proof}

\section{Regluing the two boundary surfaces}\label{sec:meridians}

\subsection{The cut along the pair of pants}\label{sec:cutting}
Return to the three marked cusps of $M$. In the case covered by Proposition~\ref{pants}, let $P_0$ be the properly embedded totally geodesic pair of pants given by that proposition. Sufficiently far out, each marked cusp torus meets $P_0$ in a single essential circle. A dual loop on that torus crosses $P_0$ once, so $P_0$ is nonseparating. The completion $N$ of the complement in its path metric is connected. It has two geodesic boundary components, both isometric to $P_0$. Figure~\ref{fig:banks} shows how the three marked cusps become annular cusps. All other cusps remain toral. Since $P_0$ has three-dimensional measure zero, $\Vol N=\Vol M$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\foreach \x in {0,7.1}{
  \draw[ink,line width=.75pt,fill=ink!4] (\x,0) circle (.78);
  \foreach \dx/\dy/\s in {0/.39/1,-.36/-.22/2,.36/-.22/3}{
  \filldraw[teal,fill=white,line width=.75pt] (\x+\dx,\dy) circle (.174);
  \node[font=\sffamily\scriptsize,text=teal] at (\x+\dx,\dy){\s};
  }
}
\node[ink,left] at (-.88,0){$P_+$};
\node[ink,right] at (7.98,0){$P_-$};
\draw[teal,thick] (.73,.32) to[out=22,in=158] (6.37,.32);
\draw[teal,thick] (.8,0) -- (6.3,0);
\draw[teal,thick] (.73,-.32) to[out=-22,in=-158] (6.37,-.32);
\foreach \y/\k in {.87/1,0/2,-.87/3}
  \node[fill=white,inner xsep=4pt,inner ysep=1pt,text=teal] at (3.55,\y){annulus $\k$};
\end{tikzpicture}
\caption{Each marked cusp opens into an annulus between the two copies of the same surface. The punctures of the copies are therefore paired.}\label{fig:banks}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:cusps}]
Suppose $M$ has at least three cusps and $\Vol M\le5.55$. The reduction in Section~\ref{sec:reduction} either identifies $M$ with $\Mg$ or gives the cut $N$ just described. In the latter case each annular cusp joins the two boundary components of $N$. Since $\Vol N\le5.55$, Theorem~\ref{thm:boundary} identifies $N$ with $D$ or $C$. The original gluing reverses the boundary orientation and matches the punctures paired by the annular cusps. Corollary~\ref{glue} therefore gives $M\cong\Mg$. By Section~\ref{sec:value}, $\Mg$ has volume $\VM<5.55$. Since it has exactly three cusps, it realizes the minimum in both classes.
\end{proof}

\subsection{Recovering the ambient group from the three periods}\label{sec:group}
There is another way to recognize $M$ once the pair of pants $P_0$ has been found. It uses only the periods of the three annular cusps from Corollary~\ref{cor:periods} and avoids the classification of the gluings. Write $\Gamma$ for the deck group of $M$.

The cut determines the distance between successive lifts of the cuff on
each of the three marked cusp tori. To reconstruct their peripheral lattices we still
need the displacement \emph{along} the cuff. Two rows of hemispheres
on opposite sides of a cusp strip determine this displacement exactly.

Normalize a lift of the pants to the vertical plane over $\R$, with
ideal triangle $(\infty,0,1)$ and surface group $\Gamma(2)$. In the
unequal case put the end of half-period $a$ at $\infty$. Recall that
\[
 t=1-m^2=\frac47,\qquad
 (a,b,c)=\frac{1}{\sqrt7}(2,2,2)
       \quad\text{or}\quad \frac{1}{\sqrt7}(4,1,1).
\]
Use the coordinates $z,-1/z,-1/(z-1)$ at the three ends, respectively.
In each the cuff acts by translation through $2$, up to sign. Write the
peripheral lattice as $\langle 2,\sigma+\ii y\rangle$, with $y>0$.
Indeed, the cuff is a single simple closed curve on the cusp torus.
Its lifts are parallel lines and a primitive transverse translation
takes one to the next. Thus $y$ is the strip width. If the corresponding
half-period is $a_i$, rescaling to width one gives $2/y=2a_i$.

\begin{lemma}\label{lem:halfstep}
In each of these coordinates the displacement satisfies
$\sigma\equiv d/2\pmod d$, where $d=2y/\sqrt7$.
\end{lemma}
\begin{proof}
At the chosen end, a maximal arc has a second horodisk of diameter
$D=ty$ on the base plane, since the first horodisk starts at height $y$.
The corresponding wall is a hemisphere tangent to the real axis with
the same Euclidean diameter $D$. To see this, invert about the point
of tangency. The hemisphere becomes a vertical plane at distance
$1/D$ in the horizontal coordinate from the base plane, and the
horodisk becomes the region above height $1/D$.

The tangency points include a full progression of spacing $d$. The
following table lists the sites needed in a period of length two.
\begin{center}
\small\begin{tabular}{@{}lccc@{}}
\toprule
End sent to infinity & $y$ & $d$ & Sites modulo $2$\\
\midrule
Any end in the equal case & $\sqrt7/2$ & $1$ & $0,1$\\
End of half-period $a$ in the unequal case & $\sqrt7/4$ & $1/2$ & $0,1,\pm1/2$\\
Either remaining end & $\sqrt7$ & $2$ & $0$ or $1$\\
\bottomrule
\end{tabular}
\end{center}
The integral sites come from the maximal seams. In the middle row the
arc returning to the same puncture gives $1/2$ and $-1/2$ by the two
maps $z\mapsto z/(\pm2z+1)$ in $\Gamma(2)$.

The same sites occur on both sides of the base plane, since the two
copies of the pants have identical decorations at the labelled cuffs.
Translate the row on the lower side by $\sigma+\ii y$ into the strip
$0\le\Im z\le y$. This translation takes the chamber below the base plane to the chamber above it. Indeed, the two vertical planes are consecutive lifts, and high in the cusp the region between them belongs to a single chamber. The translated centers have imaginary part $y-D/2$, while
the centers of the original upper row have imaginary part $D/2$.
The exterior half-spaces of these walls are disjoint. Comparing all
pairs of sites therefore gives, for every $n\in\Z$,
\[
   (\sigma-nd)^2+(y-D)^2\ge D^2,\qquad
   (\sigma-nd)^2\ge (2t-1)y^2=\frac{d^2}{4}.
\]
The distance to the nearest multiple of $d$ is at most $d/2$, so
equality holds for that multiple.
\end{proof}

\begin{proof}[Alternative proof of Theorem~\ref{thm:cusps} in the case of Proposition~\ref{pants}]
Translations by $u$ in our three cusp coordinates have matrices
\[
 U_u=\begin{pmatrix}1&u\\0&1\end{pmatrix},\qquad
 B_u=\begin{pmatrix}1&0\\-u&1\end{pmatrix},\qquad
 K_u=\begin{pmatrix}1-u&u\\-u&1+u\end{pmatrix}.
\]
For two different ends the product with parameters $u,v$ has trace
$2-uv$. Thus $uv=2$ is impossible in the deck group $\Ga$, since a
trace-zero matrix gives an element of order two in $\PSL_2(\C)$.

Let $\lambda$ denote either root of $X^2-X+2=0$. We claim that $\Ga$
contains a conjugate of
\[
               \langle U_{-\lambda},B_{-\lambda},K_{-\lambda}\rangle
\]
for one choice of $\lambda$. In the equal case Lemma~\ref{lem:halfstep}
gives $\sigma\equiv\frac12\pmod1$ at each end. Modulo $2$ these
displacements are $\pm1/2$. Hence each lattice contains one of
$(1\pm\ii\sqrt7)/2$, after changing the sign of the generator if needed.
Different roots at different ends are impossible since their product
is two. Taking inverses proves the claim.

In the unequal case the lattices at $0$ and $1$ contain both doubled
roots $1\pm\ii\sqrt7$, since $\sigma\equiv1\pmod2$. At infinity
$\sigma\equiv1/4\pmod{1/2}$. The four possibilities modulo $2$ show
that this lattice contains $\lambda/2$ or $h=1-\lambda/2$ for some
choice of the root. The first possibility is excluded by the parameter
$2\bar\lambda$ at $0$. We have $U_h,B_{-2},K_{-2}\in\Ga$. Conjugation
by $z\mapsto\lambda z/2$ sends the three claimed generators to
\[
                U_h,\qquad B_{-2},\qquad U_{-h}K_{-2}U_h,
\]
respectively, since $-\lambda^2/2=h$ and $\lambda/2=1-h$.

Finally, these generators before conjugation give the holonomy of
$\Mg$, up to reflection. Indeed, in Thurston's matrices
\cite[Example~6.8.2]{Thurston} take $\alpha=(-1+\ii\sqrt7)/2$.
Conjugating by $z\mapsto-z$ and inverting the three generators gives
$U_\alpha,K_\alpha,B_\alpha$, with $\alpha=-\lambda$ for one choice of
root. Complex conjugation gives the other. We have obtained a covering
$\Mg\to M$. Its degree is $\VM/\Vol M$, which is less than two by
\eqref{eq:half} and $\VM<5.55$, since $\pi\log3>3.4$. The covering is
therefore an isometry.
\end{proof}

\apx
\section{Reproducing the finite exclusion}\label{proof}
All the data required for Lemma~\ref{lem:finite} are given below. One can either generate the subdivision by the following rule or verify a prescribed sequence of splits and improvements. The file \texttt{verify.py} implements both procedures using integers.

\subsection{Rounding conventions}
All stored endpoints are nonnegative integers in millionths. Products and powers use integers of unbounded size. Round down a lower endpoint by integer division, and round up an upper endpoint by adding one to the quotient. A split uses the same rounded midpoint in both children. To lower-bound a square root, use any nonnegative integer whose square passes the exact comparison.

\head{The radical bound.} Write $M_0=10^6$. Suppose the endpoints of $t$ in grid units are $i,j$ and the weakened ratios are $d=M_0 w/P$, $D=M_0 W/P$, with integer $P,w,W$. For $a=iP+M_0^2w$ and $b=M_0^2W$ compute
\[
       R_i=\left\lfloor
           \frac{\pos{4M_0^2\,i w P+2ab-a^2-b^2}}{4P^2}\right\rfloor .
\]
A value $r$ with $r^2\le\min(R_i,R_j)$ gives $J_{i/M_0,j/M_0}(d,D)\ge r/M_0$. The upper bound for $F$ uses $t=(r-1)/(r+1)$ for $r=\max(1,4.65/u)$ and
\[
             F(u)\le 3.142\bigl(r-1-2(t+t^3/3+t^5/5)\bigr).
\]
This follows by retaining positive terms in $\log r=2\arcth t$.
For the calculation choose $r=\lfloor\sqrt{\min(R_i,R_j)}\rfloor$ in the radical bound. Use integer floor for $S/\min(u,v)^2$, $1/q$ and midpoints of intervals, in grid units. Use the integer quotient plus one for $q/2$, $(1+T^2)/p$ and the upper bound for $F$ in grid units, except that $F(u)=0$ is used exactly for $u\ge4.65$. The constant $.325$ is represented exactly. The quantities in the final comparison $Qm^2+qn^2+2Tmn<f$ are compared by cross multiplication.

\subsection{Subdivision rule}
Use the starting box in the proof of Lemma~\ref{lem:finite}. Write $L_i,H_i$ for the current lower and upper endpoints of the first weights and $B_i$ for the three lower bounds on the second weights. Here the indices $1,2,3$ refer to the pairs in the order $x,y,z$.
\begin{enumerate}
\item Discard the box if $\sum L_i>9.49$. Also discard it if the first ordering violates \eqref{pair}. For the latter use $p=S/\min(u,v)^2$, $q=1.155$ after outward rounding. Test $p>q$ or $J_{p,q}(d,D)+J_{p,q}(D,D)>1$.
\item Make at most six passes. Before each pass discard the box if the sum of the three upper bounds in \eqref{fee}, evaluated at the current lower endpoints, is less than $1.425$. In the order $3,2,1$, improve $B_i$ using the corresponding ordering. Set $a=\lfloor100B_i\rfloor$ and $b=561$. While $a+1<b$ let $c=\lfloor(a+b)/2\rfloor$. If the test in Section~\ref{improve} excludes $U\le c/100$, replace $a$ by $c$. Otherwise replace $b$ by $c$. Set $B_i=\max(B_i,a/100)$. Only a successful exclusion raises a lower bound, so this search requires no monotonicity assumption on the test.
\item Stop the passes if no bound changed. After each pass that changes any bound, test \eqref{pair}. Test \eqref{fee} again after the passes. Within the test of Section~\ref{improve} bisect the $h$ interval only if neither inequality has already excluded it, to depth at most four. A split excludes its parent exactly when both children are excluded.
\item Otherwise split a widest first-weight interval, breaking ties by smallest index. At a split of coordinate $i$ at $c$, lower $H_j$ to $\min(H_j,c)$ for $j\le i$ in the left child. In the right child raise both $L_j$ and $B_j$ to at least $c$ for $j\ge i$. Apply the same procedure recursively to both children.
\end{enumerate}

\head{Checking the subdivision.} There are $566$ splits and $2998$ successful improvements. The area test removes $19$ boxes, the separation test $200$ and the volume test $348$. These account for all $567$ leaves.

The file \texttt{certificate.tsv} records this tree in prefix order. An internal node gives a split or a new lower bound on a second weight. A leaf specifies one of the three exclusions. A verifier need only check the local inequalities and visit both children of every split. The file \texttt{check\_certificate.py} performs this check using rational arithmetic independently of the search procedure.


\clearpage
\begin{thebibliography}{GHM+21}
\bibitem[Ada85]{Adams} C~C Adams, \biblink{https://doi.org/10.2307/1999666}{Thrice-punctured spheres in hyperbolic $3$-manifolds}, Trans. Amer. Math. Soc. \textbf{287} (1985), 645--656.

\bibitem[Ada02]{Density} C~C Adams, \biblink{https://doi.org/10.1017/S0013091501000025}{Cusp densities of hyperbolic $3$-manifolds}, Proc. Edinb. Math. Soc. \textbf{45} (2002), 277--284.

\bibitem[AST07]{AST} I Agol, P~A Storm, W~P Thurston, \biblink{https://arxiv.org/pdf/math/0506338\#page=14}{Lower bounds on volumes of hyperbolic Haken $3$-manifolds}, with an appendix by N Dunfield, J. Amer. Math. Soc. \textbf{20} (2007), 1053--1077.

\bibitem[AZ22]{AZ} I Agol, Y Zhang, \emph{Guts in sutured decompositions and the Thurston norm}, \arxiv{2203.12095} (2022).

\bibitem[BBF$^+$14]{Additivity} M Bucher, M Burger, R Frigerio, A Iozzi, C Pagliantini, M~B Pozzetti, \biblink{https://people.math.ethz.ch/~burger/pub/2014_Isometric_embeddings.pdf\#page=5}{Isometric embeddings in bounded cohomology}, J. Topol. Anal. \textbf{6} (2014), 1--25.

\bibitem[CFW10]{CFW} D Calegari, M~H Freedman, K Walker, \biblink{https://arxiv.org/pdf/0802.3208\#page=32}{Positivity of the universal pairing in $3$ dimensions}, J. Amer. Math. Soc. \textbf{23} (2010), 107--188.

\bibitem[CW10]{Thue} H-C Chang, L-C Wang, \emph{A simple proof of Thue's theorem on circle packing}, \arxiv{1009.4322} (2010).

\bibitem[FHS83]{FHS} M Freedman, J Hass, P Scott, \biblink{https://www.math.ucdavis.edu/~hass/Research/Papers/Minimal/FreedmanHassScott82.pdf}{Least area incompressible surfaces in $3$-manifolds}, Invent. Math. \textbf{71} (1983), 609--642.

\bibitem[Fri05]{Frigerio} R Frigerio, \emph{Commensurability of hyperbolic manifolds with geodesic boundary}, \arxiv{math/0502209} (2005).

\bibitem[GHM$^+$21]{GHMTY} D Gabai, R Haraway, R Meyerhoff, N Thurston, A Yarmola, \emph{Hyperbolic $3$-manifolds of low cusp volume}, \arxiv{2109.14570} (2021).

\bibitem[Juh07]{Juhasz} A Juh\'asz, \emph{Floer homology and surface decompositions}, \arxiv{math/0609779} (2007).

\bibitem[Kin15]{Kin} E Kin, \biblink{https://nyjm.albany.edu/j/2015/21-25v.pdf}{Dynamics of the monodromies of the fibrations on the magic $3$-manifold}, New York J. Math. \textbf{21} (2015), 547--599.

\bibitem[Prz01]{Przeworski} A Przeworski, \biblink{https://przeworskia.people.charleston.edu/papers/tubes.pdf}{Tubes in hyperbolic $3$-manifolds}, manuscript dated February 19, 2001.

\bibitem[Pur20]{Purcell} J~S Purcell, \biblink{https://users.monash.edu/~jpurcell/book/HypKnotTheory.pdf}{Hyperbolic knot theory}, Graduate Studies in Mathematics \textbf{209}, American Mathematical Society, Providence, RI (2020).

\bibitem[Thu79]{Thurston} W~P Thurston, \biblink{https://library.slmath.org/nonmsri/gt3m/PDF/Thurston-gt3m.pdf}{The geometry and topology of three-manifolds}, Princeton University lecture notes (1980), electronic edition 1.1 (2002).

\bibitem[Wal68]{Wald} F Waldhausen, \biblink{https://www2.math.uic.edu/~kauffman/Waldhausen.pdf\#page=22}{On irreducible $3$-manifolds which are sufficiently large}, Ann. of Math. \textbf{87} (1968), 56--88.

\bibitem[Wan26]{Wang} S Wang, \biblink{https://hexagonmath.org/pdf/2612.04376v1}{Volume per cusp in hyperbolic three-manifolds}, Hexagon 2612.04376v1 (2026).

\bibitem[Yos13]{Yos4} K Yoshida, \biblink{https://msp.org/pjm/2013/266-2/pjm-v266-n2-p11-s.pdf\#page=8}{The minimal volume orientable hyperbolic $3$-manifold with $4$ cusps}, Pacific J. Math. \textbf{266} (2013), 457--476.

\bibitem[Yos19]{Yoshida} K Yoshida, \emph{Unions of $3$-punctured spheres in hyperbolic $3$-manifolds}, \arxiv{1708.03452v4} (2019).

\bibitem[Zha20]{Thesis} Y Zhang, \biblink{https://escholarship.org/uc/item/6hs2x341}{Guts, Dehn fillings and volumes of hyperbolic manifolds}, PhD thesis, University of California, Berkeley (2020).

\bibitem[Zha23]{Zhang} Y Zhang, \emph{Guts and the minimal volume orientable hyperbolic $3$-manifold with $3$ cusps}, \arxiv{2304.09950} (2023).
\end{thebibliography}
\end{document}